\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,needspace,xcolor,tikz-cd}
\usepackage[authoryear,square]{natbib}
\setcitestyle{aysep={},citesep={,}}
\let\cite\citep
\usepackage[colorlinks=true,linkcolor=blue!48!black,citecolor=blue!48!black,urlcolor=blue!48!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Shutao Bi},pdftitle={Termination of log flips in dimension five},
  pdfsubject={Log canonical pairs, log discrepancies and local Cartier indices},
  bookmarksnumbered=true,bookmarksopen=false}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cO}{\mathcal O}
\newcommand{\cS}{\mathcal S}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\ic}{\mathrm{IC}}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\one}{\mathbf 1}
\newcommand{\reg}{\mathrm{reg}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Exc}{Exc}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\ev}{ev}

\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Tot}{Tot}

\DeclareMathOperator{\divi}{div}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\allowbreak#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\allowbreak#1}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,topsep=.4em,itemsep=.25em}
\numberwithin{equation}{section}
\title{\vspace{-0.6em}\bfseries Termination of log flips in dimension five}
\author{Shutao Bi}
\date{\vspace{-0.7em}\small December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $(X,B)$ be a complex log canonical pair of dimension at most five, projective over a
quasi-projective variety $U$, with $B$ an $\R$-boundary. We prove that every sequence of
$(K_X+B)$-flips over $U$ is finite. We lift the flips to finite sequences of steps of a dlt
minimal model program. After reduction to a $\Q$-factorial klt pair, we show that the log
discrepancies on the resulting sequence take only finitely many values in each bounded
interval. We count divisors of log discrepancy at most two and obtain a gap immediately above
two. To control larger values, we consider a cyclic action of order $r$ on a Gorenstein klt
index cover. Over a component of the fixed locus we construct two monomial valuations on a
resolution. Their values on each eigenfunction recover its character and the inverse
character modulo $r$. The sum of their log discrepancies is at most $r$ times the codimension
of the component. This estimate and the gap give uniform bounds on the local Cartier indices
of the rational adjoints in a fixed convex decomposition.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\section{Introduction}\label{sec:ff-start}

Let $(X,B)$ be a log canonical pair, projective over $U$. Suppose that we choose a
$(K_X+B)$-negative extremal ray over $U$, that its contraction is small, and that we perform
the flip. On the new model we can again choose any negative extremal ray with small
contraction. Can we continue indefinitely?

\begin{thm}\label{ff:main}
Let $(X,B)$ be an ordinary log canonical pair over $\C$ with $B$ an $\R$-boundary and $K_X+B$
$\R$-Cartier. Suppose that $\dim X\leq 5$ and that $X$ is projective over a quasi-projective
variety $U$. Then every sequence of $(K_X+B)$-flips over $U$ is finite.
\end{thm}

For projective klt fivefolds, Han, Liu and Zhuang give a uniform bound on the length of an MMP
if $K_X+B$ is big, or if $K_X+B$ is pseudo-effective and $B$ is big \cite[Theorem~1.1]{HLZ}.
Here we allow arbitrary $K_X+B$. The estimates in our proof depend on the given sequence of
flips.

\subsection*{Log discrepancies along a sequence}

Write $(X_i,B_i)$ for the successive pairs and $A_i(v)$ for the log discrepancy of a prime
divisor $v$ over $X_i$. A flip increases $A_i(v)$ precisely when the flipping locus contains
the centre of $v$. A bound on the number of increases for one $v$ leaves open the possibility
that each flip increases the log discrepancy of a different divisor. Shokurov related
termination to the ascending chain condition and lower semicontinuity for minimal log
discrepancies \cite{Sho}. We use the following finiteness assertion for a single sequence.
After the reduction to $\Q$-factorial klt pairs, we show that for each $R>0$ the set
\begin{equation}\label{eq:finite-intro}
 \bigcup_i\{A_i(v)\mid v\text{ a prime divisor over }X_i,\ A_i(v)\le R\}
\end{equation}
is finite. For fixed $i$ this follows at once from a log resolution. To see what uniformity in
$i$ gives, suppose the sequence is infinite and take the least $A_i(v)$ among the divisors
whose log discrepancy increases at some step $j\ge i$. These minima form a bounded
nondecreasing sequence, so finiteness forces them to stabilize. Specialization then gives a
subvariety on whose strict transforms the rank of a space of complete cycle classes must
decrease infinitely often.

Consider first the upper bound $R=2$. On a smooth fivefold with zero boundary, blowing up the
generic point of any subvariety of codimension two gives a divisor of log discrepancy two.
There are infinitely many such divisors. We therefore work on terminalizations and subtract one
for each centre of codimension two, in addition to the contributions from the boundary. Under a
birational map which is an isomorphism in codimension one, the number of centres omitted from
the common open set can be different on the two sides. On a terminal fivefold $Y$ the required
correction is
\[
 r_3(Y)-\dim_\Q\Gr^W_6 H^7(Y,\Q),
\]
where $r_3(Y)$ is the rank of the subspace of $H_6(Y,\Q)$ generated by complete threefolds. We
bound the dimension of the weight-six quotient by the number of exceptional divisors of log
discrepancy two centred on irreducible surfaces in $\operatorname{Sing}Y$.

Our count uses the weighted difficulty of Alexeev, Hacon and Kawamata \cite[\S2]{AHK}. The
preprint \cite{OAI} concerns projective log canonical fourfolds with rational boundary. J.~Liu
treats relative log flips of fourfolds with real boundary \cite[Theorem~1.3]{LiuF}. We adapt
the argument of \cite[\S\S5--6]{LiuF} to the terminalizations in our sequence and proceed by
induction through dimensions three, four and five. The count up to and including two is needed
only in dimension five. In that dimension it gives a number $s>0$ such that
\begin{equation}\label{eq:gap-intro}
                 A_i(v)\notin(2,2+s]\qquad\text{for all }i,v.
\end{equation}

\subsection*{A cyclic action}

To see why the right-hand gap at two is useful, consider the action of $\mu_r$ on $\A^5$ with
weights $(1,-1,1,-1,1)$, where $r\ge3$. Take the least positive residues of the weights of
$\zeta=\exp(2\pi\sqrt{-1}/r)$ and $\zeta^{-1}$ and form the monomial valuations with weight
vectors
\[
       (1,r-1,1,r-1,1),\qquad (r-1,1,r-1,1,r-1).
\]
Their log discrepancies are $2r+1$ and $3r-1$. Every invariant polynomial is a sum of invariant
monomials, whose weights are divisible by $r$ for both valuations. Since the invariant field is
the fraction field of the invariant ring, both value groups on this field lie in $r\Z$.
Let $x_1,\ldots,x_5$ be the coordinates in the indicated order. The first valuation
takes the value $r$ on $x_1^r$ and the second takes the value $r$ on $x_2^r$.
The quotient map is \'etale in codimension one. Hence the normalized restrictions have log discrepancies
\[
                           2+\frac1r,\qquad 3-\frac1r.
\]
Their sum is five. The smaller value approaches two from above as the order of the group increases.

The following result gives a substitute for this calculation on a singular variety. Write
$A_Y=A_{Y,0}$ and extend $A_Y$ homogeneously to positive integral multiples of divisorial
valuations. We use pullback for the action on functions and differential forms.

\begin{thm}\label{th:opposite}
Let $Y$ be a Gorenstein klt variety of dimension $2\le d\le5$. Let $h$ be an automorphism of
order $r>1$ such that $\langle h\rangle$ acts freely in codimension one. Let $S$ be an
irreducible component of the fixed locus of $h$. Put $\zeta=\exp(2\pi\sqrt{-1}/r)$, and write
$\zeta^\kappa$ for the character on the fibre of $\omega_Y$ at the generic point of $S$.

There exist positive integral multiples $w_+,w_-$ of divisorial valuations, both centred at $S$, with
\begin{equation}\label{ff:opp}
 \frac{A_Y(w_+)+A_Y(w_-)}r\le \codim_Y S,
 \qquad A_Y(w_\pm)\equiv\pm\kappa\pmod r .
\end{equation}
For every $f\in\C(Y)^*$ satisfying $h^*f=\zeta^j f$, the same two valuations satisfy
$w_\pm(f)\equiv\pm j\pmod r$.
\end{thm}

We apply Theorem~\ref{th:opposite} to a finite abelian cover on which the canonical divisor and
the components of $B_i$ become Cartier. One of the two valuations has log discrepancy at most
$5r/2$. If the canonical character is sufficiently close to the identity, this log discrepancy
divided by $r$ is close to an integer, hence at most $2+s$. By \eqref{eq:gap-intro} the
normalized valuation downstairs has log discrepancy at most two for the pair. The congruences
then allow us to bound the local Cartier indices of the rational adjoint divisors in a fixed
convex decomposition of $K_{X_i}+B_i$. This proves finiteness of \eqref{eq:finite-intro} for
arbitrary $R$.

\subsection*{Specialization and the two branches of a node}

For an irreducible closed subvariety $Z\subsetneq X$ let $m_{X,B}(Z)$ denote the minimal log
discrepancy at $\eta_Z$, with centre exactly $Z$. We put $m_{X,B}(X)=0$. The specialization
result we use is the following case of the lower semicontinuity problem studied by Ambro
\cite{Amb}.

\begin{prop}\label{th:spec}
Let $(X,B)$ be a $\Q$-factorial klt pair of dimension at most five. For irreducible closed
subvarieties $W\subseteq Z\subseteq X$ one has
\begin{equation}\label{ff:lsc}
              m_{X,B}(W)\le m_{X,B}(Z)+\dim Z-\dim W .
\end{equation}
\end{prop}

We prove Proposition~\ref{th:spec} and Theorem~\ref{th:opposite} by comparing dimensions of
spaces of truncated disks. For specialization we follow Liu \cite[\S\S3--6, 9.1]{LiuS}. A disk
transverse to a divisor computing $m_{X,B}(C)$ for a curve $C$ moves with its centre on $C$. As
the centre specializes, several points of intersection with a discriminant divisor may come
together. Liu's dimension estimate at the unmarked points allows us to compare the two fibres
of evaluation at the marked point.

For the cyclic action we use a smoothing $uv=s^L$ of a node. The automorphism acts with weights
$1$ and $-1$ on the two branches of the central fibre. Counting coefficients on the branches
separately introduces the fractions $j/r$ and $(r-j)/r$ for a primitive element of character
$\zeta^j$. Their sum is one. We show that the equation of the primitive element imposes one
further independent condition when the two branches are glued. This gives the bound in
\eqref{ff:opp}.

Section~\ref{sec:reduction} deduces termination from the finiteness of \eqref{eq:finite-intro}
and the inequality \eqref{ff:lsc}. Sections~\ref{ff:spectrum} and~\ref{sec:weight} establish
the discrepancy count, and Section~\ref{ff:torus} uses Theorem~\ref{th:opposite} to pass from
the count to the index bound. We prove the two local assertions in Sections~\ref{ff:disks}
and~\ref{ff:node}. Appendix~\ref{ff:unmarked} proves the estimate for unmarked disks over a
possibly non-$\Q$-factorial base. Appendix~\ref{ff:curves} gives the construction of the
rational curves used in that proof.

\section{A termination criterion for a sequence of flips}\label{sec:reduction}

We work over $\C$. Varieties are integral and quasi-projective. In a pair $(X,B)$ the variety
$X$ is normal, $B$ is an effective $\R$-divisor with coefficients in $[0,1]$, and $K_X+B$ is
$\R$-Cartier. We use the terminology of \cite{KM,Kol}. A divisor over $X$ will mean a prime
divisor on a normal variety proper and birational over $X$, identified with its normalized
divisorial valuation. Its centre $c_X(v)$ is a closed subvariety. We choose canonical divisors
compatibly on birational models. Thus if $g\colon Y\to X$ is a model on which $v=\ord_E$, then
\[
 A_{X,B}(v)=1+\ord_E\bigl(K_Y-g^*(K_X+B)\bigr).
\]

\subsection{The exceptional loci of a flip}

We write a sequence of log flips over $U$ as
\begin{equation}\label{eq:diagram}
\begin{tikzcd}[column sep=large,row sep=1.4em]
 (X_i,B_i)\arrow[rr,dashed,"\phi_i"]\arrow[dr,"f_i"']&&
 (X_{i+1},B_{i+1})\arrow[dl,"f_i^+"]\\
 & Z_i\arrow[d]&\\
 & U &
\end{tikzcd}
\qquad D_i=K_{X_i}+B_i .
\end{equation}
Here $f_i$ and $f_i^+$ are nontrivial small projective birational morphisms to a normal
variety, $B_{i+1}$ is the strict transform of $B_i$, and $-D_i$ and $D_{i+1}$ are ample over
$Z_i$. We call the flip elementary if both relative Picard numbers over $Z_i$ are one. All
models and targets are projective over $U$. Indeed, properness over $U$ descends under a proper
surjection, and a proper morphism from a quasi-projective variety is projective.

The proper projections from the normalized graph of $\phi_i$ identify the sets of divisorial
valuations admitting a centre on the two models. Write $A_i=A_{X_i,B_i}$ and set
$F_i=\Exc f_i$, $F_i^+=\Exc f_i^+$.

\begin{lem}\label{lem:strict}
The images $f_i(F_i)$ and $f_i^+(F_i^+)$ coincide. For every divisor $v$ over $X_i$ we have
$A_i(v)\le A_{i+1}(v)$, and
\begin{equation}\label{ff:strict}
 A_i(v)<A_{i+1}(v)
 \ \Longleftrightarrow\ c_{X_i}(v)\subseteq F_i
 \ \Longleftrightarrow\ c_{X_{i+1}}(v)\subseteq F_i^+ .
\end{equation}
\end{lem}

\begin{proof}
Let $p,q$ be the two projections from the normalized graph. The divisor
\[
                   G=p^*D_i-q^*D_{i+1}
\]
is exceptional for both projections. Since the graph is finite over its image in
$X_i\times_{Z_i}X_{i+1}$, the divisor $-G$ is ample over $Z_i$. The negativity lemma gives
$G\ge0$. Every curve on the graph contracted over $Z_i$ has negative intersection with $G$,
hence lies in its support. For this assertion with real coefficients, write $G$ as a positive
linear combination of effective $\Q$-Cartier $\Q$-divisors. Such an expression exists by
writing $G$ in terms of finitely many Cartier divisors and imposing the support and sign
conditions on their coefficients. These are rational polyhedral conditions.

The fibres of the graph over $Z_i$ are connected. Curves cover every positive-dimensional
fibre, so the whole fibre lies in $\Supp G$. If one contraction were an isomorphism near a
point over which the other had a positive-dimensional fibre, the graph there would be
isomorphic to the latter model. Exceptionality would give $G=0$ there. This proves the
assertion on the images and gives
\[
                     \Supp G=p^{-1}F_i=q^{-1}F_i^+.
\]
The order of $G$ at $v$ is $A_{i+1}(v)-A_i(v)$. Pulling back the effective rational summands of
$G$ proves \eqref{ff:strict}.
\end{proof}

\subsection{Reduction to klt pairs}

\begin{prop}\label{prop:lift}
Assume termination of relative flips for $\Q$-factorial klt pairs of dimensions less than $d$.
If an infinite sequence \eqref{eq:diagram} exists for a log canonical pair of dimension $d$,
there is an infinite sequence of elementary flips of a $\Q$-factorial klt pair of dimension $d$
over the same base. We may assume that every flipping and flipped locus of the latter sequence
is complete.
\end{prop}

\begin{proof}
The models and contraction targets have the same closed image in $U$ by properness and
birationality. We replace $U$ temporarily by the normalization of this image. The maps from the
normal models and targets factor through the normalization. Projectivity follows from the graph
embedding, and the contracted curves are unchanged. We work over this normal base in both
applications of special termination below. Composing the resulting diagrams with the finite
morphism to the original $U$ preserves projectivity and the set of contracted curves.

Apply \cite[Lemma~3.1]{LMT} to the given sequence of small ample quasi-flips. We obtain crepant
$\Q$-factorial dlt blow-ups $h_i\colon (V_i,\Delta_i)\to (X_i,B_i)$ and, for each $i$, a finite
$(K_{V_i}+\Delta_i)$-MMP over $Z_i$ from $V_i$ to $V_{i+1}$. With compatible canonical divisors
we have
\[
                 K_{V_i}+\Delta_i=h_i^*D_i.
\]
Indeed, start the construction in \cite[Lemma~3.1]{LMT} with a crepant dlt blow-up satisfying
$(h_0)_*\Delta_0=B_0$. Each lifted program pushes its boundary forward, and the prescribed
flips are small. Thus $(h_i)_*\Delta_i=B_i$ for every $i$. The difference of the two divisors
in the displayed equality is exceptional and numerically trivial over $X_i$, so it vanishes
by the negativity lemma applied with both signs.

For a curve contracted by $f_i$, cut a component of its inverse image dominating the curve by sufficiently ample
divisors to obtain a multisection. The adjoint divisor on $V_i$ has negative degree on this
multisection, whereas the adjoint on $V_{i+1}$ is nef over $Z_i$. Thus the MMP over $Z_i$ has
at least one step. If its successive log discrepancies at $v$ are $a_0,\ldots,a_m$, then
\[
                  A_{i+1}(v)-A_i(v)=\sum_{\ell=0}^{m-1}(a_{\ell+1}-a_\ell).
\]
Each summand is nonnegative by negativity. In particular a strict increase in the prescribed
flip gives a strict increase at some step of its lift.

The concatenation of these finite programs is an infinite MMP over $U$. A divisorial
contraction strictly lowers the relative Picard number. Pullback is injective by the
multisection argument. Every class in its image has degree zero on the contracted curves,
whereas a relatively ample class has positive degree there. At a flip, strict transform
identifies the two relative numerical divisor spaces. Indeed if $L\equiv_U0$ and $L'$ is its
transform, both are $\R$-Cartier by $\Q$-factoriality. On the graph the difference $p^*L-q^*L'$
is $q$-exceptional and numerically trivial over the target of $q$, hence zero. Lifting curves
gives $L'\equiv_U0$. The inverse map gives the reverse identification.

Discard an initial segment ending at some $V_i$ after the last divisorial contraction. Special
termination \cite[Theorem~1.1]{LMT} now applies by the lower-dimensional hypothesis. Eventually
the flipping loci miss the integral part of the dlt boundary. By Lemma~\ref{lem:strict} the
maps are isomorphisms near this divisor and its transforms miss the flipped loci. Subtracting
the integral part gives a klt pair. On both sides the subtracted divisor has degree zero on
every contracted curve, so all the remaining steps are elementary flips for the new pair. The
discrepancy differences are unchanged, since the subtracted divisor has isomorphic
neighbourhoods on the two sides and is disjoint from both exceptional loci.

Write the resulting sequence again as in \eqref{eq:diagram}, with structure maps
$\pi_i\colon X_i\to U$. If $\dim U>0$, choose a very general hyperplane section $H$ of a
projective closure of $U$, restricted to $U$. We can require $H$ to meet every
positive-dimensional irreducible component of every $\pi_i(F_i)$. For each such component a
general hyperplane cuts its closure in a set of dimension one less and cuts the boundary in
smaller dimension. There are only countably many conditions.

On a log resolution of the first klt pair, a general member of the pulled-back linear system is
reduced, contains no exceptional prime and meets every stratum transversely. Thus
$(X_0,B_0+\pi_0^*H)$ is lc. The divisors $\pi_i^*H$ are strict transforms of one another and
their pullbacks to each graph agree. Consequently the same maps are flips of the lc pairs
$(X_i,B_i+\pi_i^*H)$. Special termination implies $F_i\cap\pi_i^{-1}H=\varnothing$ for $i\gg0$.
The images of both exceptional loci in $U$ are therefore finite. Projectivity over $U$ gives
completeness. If $U$ is a point the conclusion holds from the outset.
\end{proof}

\subsection{Minimal log discrepancies and complete cycles}

We recall the log smooth calculation used below. Let $g\colon V\to X$ be a log resolution of a
klt pair. Let $G$ be the reduced simple normal crossings divisor consisting of the exceptional
divisors of $g$ and the strict transforms of the components of $B$. We may also include further
components with coefficient zero in the crepant boundary. Let $G_1,\ldots,G_h$ be the
components containing $c_V(v)$, and put $a_l=A_{X,B}(G_l)$, $n_l=v(G_l)$ and
$c=\codim_V c_V(v)$. Then
\begin{equation}\label{ff:excess}
 A_{X,B}(v)=\sum_{l=1}^h n_l a_l+e,\qquad
 e=A_{V,G}(v)\in\Z_{\ge c-h}.
\end{equation}
Indeed we may complete the equations of the $G_l$ to a regular system of parameters at the
generic point of the centre and use log canonicity of the reduced coordinate hyperplanes. If
$e=0$, the centre is the closure of a stratum, and $v$ is monomial there. To see this, blow up
the stratum near its generic point and take the reduced total transform. This is crepant for
$(V,G)$. As long as $h>1$, the sum of the orders of the components through the new centre
decreases by $(h-1)\min_l n_l$. The successive centres are strata, so this procedure exhibits
$v$ as a divisor after finitely many blow-ups.

Since every $a_l$ is positive, the log discrepancies of a fixed klt pair are bounded away from
zero and take only finitely many values in a bounded interval. In particular the minima
defining $m_{X,B}$ are attained for every $Z\subsetneq X$. Along \eqref{eq:diagram} a positive
lower bound for $A_0$ works for all $A_i$ by Lemma~\ref{lem:strict}.

\begin{lem}[{\cite[Theorem~2.2 and Proposition~2.3]{Amb}}]\label{lem:generic}
For a klt pair $(X,B)$ the function $x\mapsto m_{X,B}(x)$ on closed points is constructible.
For a general closed point $x$ of an irreducible subvariety $Z$,
\[
                       m_{X,B}(x)=m_{X,B}(Z)+\dim Z.
\]
\end{lem}
\begin{proof}
If $Z=X$, take $x$ smooth and outside the boundary. For $Z\subsetneq X$ and a stratum $T$ of
$G$ with nonempty fibre $T_{\eta_Z}$, let $a_l$ run through the log discrepancies of the
components containing $T$. The least log discrepancy of a divisor whose centre on $V$ has
generic point in $T$ and dominates $Z$ is
\[
                  \sum_l a_l+\dim T-\dim Z-\dim T_{\eta_Z}.
\]
Indeed \eqref{ff:excess} gives the lower bound. Take the closure of a largest component of
$T_{\eta_Z}$ and blow up at its generic point, or take that closure itself if it is a divisor.
This realizes the bound. Minimize over $T$, using constructibility of the fibre dimensions for
the finitely many maps $T\to X$.
\end{proof}

For a variety $T$ define
\[
 r_w(T)=\dim_\Q\Span\{[L]\in H_{2w}(T,\Q)\mid
            L\subset T\text{ complete and irreducible},\ \dim L=w\}.
\]
Here and below homology and cohomology are those of the associated complex analytic spaces. We
use rational coefficients throughout.

\begin{lem}\label{lem:pairs}
Suppose $T$ and $T'$ are projective over the same base and have isomorphic dense opens over
that base, with complete complements $A,A'$. The projections from the closure of the graph
identify the relative homology of $(T,A)$ and $(T',A')$, and the relative cohomology as mixed
Hodge structures. Under this identification the images of the spans of complete $w$-cycles in
relative homology coincide.
\end{lem}
\begin{proof}
The inverse images of $A,A'$ on the graph agree, say with $P$. Both projections are proper and
are isomorphisms over the indicated opens. They induce homeomorphisms of the spaces obtained by
collapsing $P,A,A'$ to a point, since the projections are closed surjections. If either
complement is empty the graph projections give an isomorphism, by properness. Triangulation
gives the relative identifications. The cohomology maps are induced by algebraic maps of pairs,
hence are isomorphisms of mixed Hodge structures \cite[Example~8.3.8 and Proposition~8.3.9]{DelIII}.

A complete irreducible $w$-fold contained in the complement has zero relative class. Any other
such $w$-fold has a complete strict transform on the graph. Its image on the other side has
dimension $w$ and the two cycles define the same relative class. This works in both directions.
\end{proof}

\subsection{The least log discrepancy that will increase}\label{ff:end}

\begin{prop}\label{prop:stop}
Consider a sequence \eqref{eq:diagram} of flips of $\Q$-factorial klt pairs with complete
flipping and flipped loci. Suppose \eqref{ff:lsc} holds on each model and
\eqref{eq:finite-intro} is finite for every $R>0$. Then the sequence terminates.
\end{prop}

\begin{proof}
Suppose the sequence is infinite. Put
\[
 \alpha_i=\min\{ A_i(v)\mid A_j(v)<A_{j+1}(v)
                                      \text{ for some }j\ge i\}.
\]
The set is nonempty. Applying \eqref{ff:lsc} to a component of $F_i$ and to $X_i$ bounds the
minimum by $d=\dim X_i$. The sets of valuations in the definition decrease under inclusion and
$A_i(v)$ is nondecreasing for each $v$. Thus $\alpha_i$ is nondecreasing. By
\eqref{eq:finite-intro} we may renumber so that $\alpha_i=\lambda$ for every $i$.

Only finitely many $v$ with $A_i(v)=\lambda$ satisfy $A_i(v)<A_{i+1}(v)$ at a given step.
Indeed, principalize the ideal of $F_i$ on a log resolution. The centre of such a $v$ lies on a
component of the inverse image of $F_i$. By \eqref{ff:strict} this component has log
discrepancy at least $\lambda$. In \eqref{ff:excess} this component alone contributes at least
$\lambda$. Hence its order is one, there are no other components through the centre, and $e=0$.
Thus $v$ is the order of the component itself.

For each $i$ take a valuation realizing $\alpha_i$. It has undergone no strict increase before
$i$, since any earlier increase would have started at a value at least $\lambda$. Its first
strict increase therefore occurs at some $j\ge i$ and starts at $\lambda$. There are infinitely
many distinct such valuations with unbounded first indices $j$. For any one of them set
$W=c_{X_0}(v)$. Until step $j$ the maps are isomorphisms at the successive generic points of
$W$. Every divisor with centre exactly $W$ consequently has its first strict increase at $j$.
Each of these divisors has initial log discrepancy at least $\alpha_0=\lambda$, with equality
for $v$. Hence $m_{X_0,B_0}(W)=\lambda$.

Stratify $X_0$ by Lemma~\ref{lem:generic}. We can choose infinitely many of the centres $W$ of
one dimension $w$, with distinct first indices, whose generic points lie in one irreducible
stratum with closure $Z$. Applying the lemma to $W$ and $Z$ gives
\begin{equation}\label{eq:lambda}
             m_{X_0,B_0}(Z)+\dim Z=\lambda+w,\qquad \dim Z>w.
\end{equation}
Indeed equality of dimensions would give only the centre $Z$ and one first index. If
$Z\ne X_0$, a divisor computing its minimum has log discrepancy strictly smaller than
$\alpha_0$. Its log discrepancy never increases. By \eqref{ff:strict} the successive generic
points of $Z$ therefore avoid every flipping locus. The same conclusion holds for $Z=X_0$ by
birationality.

Let $Z^{(i)}$ be the strict transform of $Z$ on $X_i$. The generic minimum on $Z^{(i)}$ is
unchanged. Put
\[
  A= Z^{(i)}\cap F_i,\qquad A'= Z^{(i+1)}\cap F_i^+ .
\]
At the generic point of each component of $A$ the minimum is at least $\lambda$. For a
component of $A'$ it is strictly greater than $\lambda$, by attainment of the minimum and
\eqref{ff:strict}. On either model \eqref{ff:lsc} and \eqref{eq:lambda} bound the minimum on a
component of dimension $e$ by $\lambda+w-e$. We conclude that
\[
                       \dim A\le w,\qquad \dim A'<w.
\]
For infinitely many $i$ a strict transform of one of the chosen $W$ lies in $A$ and $\dim A=w$.

The two transforms of $Z$ have the same closed image in $Z_i$. Thus $A$ and $A'$ map onto its
intersection with the common exceptional image. For $w=0$, the emptiness of $A'$ already gives
a contradiction. For $w>0$ the map
\[
 H_{2w}(Z^{(i+1)})\longrightarrow H_{2w}(Z^{(i+1)},A')
\]
is an isomorphism by the dimension bound on $A'$. Lemma~\ref{lem:pairs} gives
$r_w(Z^{(i)})\ge r_w(Z^{(i+1)})$. If $\dim A=w$, any $w$-dimensional component of $A$ gives a
nonzero class in the kernel of $H_{2w}(Z^{(i)})\to H_{2w}(Z^{(i)},A)$. Its pairing with the
$w$-th power of an ample class is positive. The inequality is then strict, which would give
infinitely many strict decreases of a nonnegative integer.
\end{proof}

\section{Counting divisors of log discrepancy at most two}\label{ff:spectrum}

Fix a sequence \eqref{eq:diagram} of elementary flips of a $\Q$-factorial klt pair of dimension
$3\le d\le5$, and assume that $F_i$ and $F_i^+$ are complete. In this section we study the set
\[
                   \Sigma=\bigcup_i\{A_i(v)\mid v\text{ a divisor over }X_i\}.
\]
For each fixed $v$ and $t$ there is at most one $i$ for which $A_i(v)\le t<A_{i+1}(v)$. We need
to bound this index independently of $v$.

\begin{prop}\label{prop:count}
Let $0<t<2$, or $t=2$ and $d=5$. There is an $i(t)$ such that
\[
          \{v\mid A_i(v)\le t\}=\{v\mid A_{i(t)}(v)\le t\}
                     \qquad (i\ge i(t)).
\]
In particular $\overline{\Sigma\cap(0,2]}$ is countable. If $d=5$, there exists $s>0$ with
$\Sigma\cap(2,2+s]=\varnothing$.
\end{prop}

The count for $t<2$ is a version of the difficulty in \cite[Definitions~2.3, 2.8]{AHK} and
\cite[Definition--Proposition~5.5 and Proposition~5.8]{LiuF}. We use the same terminalizations
for all $t$. We first describe how to choose them over a nonproper base.

\subsection{Compatible terminalizations}

On a fixed klt pair there are only finitely many exceptional divisors of log discrepancy at
most one. Indeed, apart from divisors on the resolution, \eqref{ff:excess} forces $e=0$ with
bounded positive orders $n_l$. A centre disjoint from $G$ and of codimension at least two gives
log discrepancy at least two. There are only finitely many strata and finitely many possible
monomial valuations with these orders.

The exceptional valuations over $X_i$ are independent of $i$ by smallness. By
Lemma~\ref{lem:strict} we may therefore discard finitely many steps so that the set
$\mathcal L$ of exceptional valuations with $A_i(v)\le1$ is independent of $i$. By
\cite[Corollary~1.4.3]{BCHM}, there is a projective birational morphism $h_i\colon Y_i\to X_i$
with $Y_i$ $\Q$-factorial extracting precisely the divisors in $\mathcal L$. Write
\begin{equation}\label{eq:terminal}
        K_{Y_i}+C_i=h_i^*D_i,\qquad C_i=\sum_{l=1}^m b_{il}S_{il}.
\end{equation}
We include among the $S_{il}$ the strict transforms of all components of $B_i$ and all
extracted primes, including those of coefficient zero. The pair $(Y_i,C_i)$ is terminal, in the
sense that $C_i\ge0$ and every divisor exceptional over $Y_i$ has log discrepancy greater than
one. The $Y_i$ are isomorphic in codimension one. We number their primes $S_{il}$ by strict
transform. For each $l$ the coefficients $b_{il}$ are nonincreasing in $i$.

\begin{lem}\label{ff:compat}
We may choose the $h_i$ so that $Y_i$ and $Y_{i+1}$ are isomorphic over
\[
                  X_i\setminus F_i\simeq X_{i+1}\setminus F_i^+ .
\]
In particular they have isomorphic open subsets whose complements are complete and of
codimension at least two.
\end{lem}
\begin{proof}
Suppose $Y_i$ is given. On a preliminary terminalization of $X_{i+1}$ take the strict transform
of an $h_i$-ample Cartier divisor $L$. Run an MMP for this transform over $X_{i+1}$.

We explain the existence of the required nef model. For a projective birational morphism
$g\colon T\to X_{i+1}$ any Cartier divisor $M$ is big over $X_{i+1}$. Indeed, choose a very
ample effective Cartier divisor $H$ on $T$. Then the sheaf $g_*\cO_T(M-H)$ is nonzero on the
isomorphism locus. After tensoring with a sufficiently high power of an ample line bundle on
the quasi-projective base it is generated by global sections. Thus $M$ is relatively linearly
equivalent to $H$ plus an effective divisor. Applying this to a Cartier multiple of the
transform $L_0$ of $L$ gives $M_0\ge0$ with $M_0\sim_{\Q,X_{i+1}}L_0$. Add $\epsilon M_0$ for
$0<\epsilon\ll1$ to the crepant klt boundary. The perturbed boundary is big over $X_{i+1}$. We
can choose an effective relatively ample scaling divisor, general and with small individual
coefficients, so that the further enlarged boundary gives a klt pair with relatively nef
adjoint. The MMP with scaling terminates by \cite[Corollary~1.4.2]{BCHM}. Its steps are
negative for the successive transforms of $L_0$. The unperturbed adjoint remains the pullback
of $D_{i+1}$ at every step.

Over the displayed open, the relative linear systems of divisible multiples of the transform of
$L$ have no fixed divisors, since sections agree under an isomorphism in codimension one of
normal varieties. This continues to hold up to a first divisorial contraction over that open.
Curves of negative degree covering its exceptional divisor would force a fixed component. Hence
no such contraction occurs there.

On this open let $L'$ be the nef transform on the final model and let $p,q$ denote the
projections of the graph to $Y_i$ and to that model. The divisor $p^*L-q^*L'$ is exceptional
over both models, $p$-anti-nef and $q$-nef. Negativity in both directions gives $p^*L=q^*L'$.
Ampleness of $L$ implies that $p$ contracts every $q$-fibre. The induced morphism to $Y_i$ is
small, hence an isomorphism since $Y_i$ is $\Q$-factorial. Indeed, a relatively ample Cartier
divisor for a small morphism to a $\Q$-factorial variety is the pullback of its pushforward.

Apply the extraction theorem once more to the unperturbed crepant pair to extract the members
of $\mathcal L$ contracted by the program. Their centres lie over $F_i^+$, and over the
complement the extraction is a small morphism to a $\Q$-factorial variety. This gives $Y_{i+1}$
with the required isomorphism. The maximal isomorphism opens have complements of codimension at
least two by the common set of prime divisors. The complements are closed subsets of
$h_i^{-1}(F_i)$ and $h_{i+1}^{-1}(F_i^+)$, so they are complete.
\end{proof}

\subsection{The calculation in codimension two}

Fix one terminalization and omit the subscript $i$. Write $a(v)=A_{Y,C}(v)$. For an irreducible
subvariety $V\subset Y$ of codimension two put
\[
       r_{Vl}=\#\{P\subset S_l^\nu\mid P\text{ a prime divisor mapping onto }V\},
\]
where $S_l^\nu$ denotes the normalization. Since $Y$ is terminal, $\cO_{Y,\eta_V}$ is a regular
local ring of dimension two. Blowing up its closed point gives
\begin{equation}\label{eq:mult}
                 \sum_l b_l\operatorname{mult}_V S_l<1.
\end{equation}
We shall use $r_{Vl}\le\operatorname{mult}_V S_l$. Indeed, on the reduced curve germ in this
regular surface, the length of the quotient by a general parameter is the multiplicity. Passing
to the normalization gives the same length, measured over the original residue field, since the
kernel and cokernel of multiplication by the parameter on the finite-length normalization
quotient have equal length. Each branch contributes at least one.

Suppose exactly one $S_l$ contains $V$ and this $S_l$ is smooth at $\eta_V$. Write $x=0$ for
its local equation and complete $x$ to parameters $x,y$. By \eqref{ff:excess}, applied also to
the divisor $y=0$ with coefficient zero, the valuations centred at $V$ with $a(v)\le2$ are
precisely the monomial orders
\begin{equation}\label{eq:echo}
           (v(x),v(y))=(m,1),\qquad
           a(v)=1+m(1-b_l)\le2,\qquad m\ge1.
\end{equation}
After the first blow-up, each successive blow-up is centred at the intersection of the last
exceptional curve with the strict transform of $x=0$, as in \cite[Example~1.4]{AHK}. Away from
the $S_l$, only the ordinary blow-up has log discrepancy at most two, and its log discrepancy
is two.

\begin{lem}\label{lem:high}
There are only finitely many $v$ with $a(v)\le2$ and $\codim_Y c_Y(v)\ge3$. For each fixed $V$
of codimension two there are only finitely many $v$ with $c_Y(v)=V$ and $a(v)\le2$.
\end{lem}
\begin{proof}
Take a log resolution with purely divisorial exceptional locus. In the second assertion
principalize the ideal of $V$ as well. Consider a valuation not represented by a divisor on the
resolution. If its centre lies in at least two components of the reduced divisor of
\eqref{ff:excess}, the sum of their log discrepancies exceeds one. Indeed the blow-up of the
stratum gives an exceptional divisor over $Y$ with that log discrepancy. Thus $a(v)\le2$ forces
$e=0$, leaving only finitely many monomial orders.

If the centre lies on just one component and this component is exceptional, its log discrepancy
exceeds one and $e\ge1$. Otherwise the resolution is an isomorphism at the generic point of the
centre. For a centre of codimension at least three, \eqref{ff:excess} gives $a(v)>2$ with one
component and $a(v)\ge3$ with none. In the second assertion principalization forces the centre
to lie on an exceptional component.
\end{proof}

For the values of $t$ in Proposition~\ref{prop:count}, put
\[
 w_t(x)=
 \begin{cases}
 \max\{0,\lfloor x/(2-t)\rfloor\}& t<2,\\
 \one_{\{x\ge0\}}&t=2,
 \end{cases}
 \quad
 \epsilon_t=w_t(0),\qquad
 d_l(t)=\sum_{m\ge1+\epsilon_t} w_t\bigl(1-m(1-b_l)\bigr).
\]
The weight of $v$ is $w_t(2-a(v))$. It is positive exactly when $a(v)\le t$. For $t=2$ the sum
defining $d_l(t)$ starts at $m=2$, since the first blow-up occurs at every codimension-two
centre.

\begin{lem}\label{lem:localcount}
The integer
\[
  q_t(V)=\sum_{c_Y(v)=V} w_t(2-a(v))-\epsilon_t-\sum_l r_{Vl}d_l(t)
\]
is nonnegative and vanishes for all but finitely many $V$.
\end{lem}
\begin{proof}
For $t<2$ the function $w_t$ is superadditive on $\R_{\ge0}$. The weight of the ordinary
blow-up is therefore at least
\[
        \sum_l \operatorname{mult}_V S_l\,w_t(b_l)
                            \ \ge\ \sum_l r_{Vl}w_t(b_l).
\]
This accounts for all terms with $m=1$. For $t=2$ the ordinary blow-up contributes $\epsilon_t=1$.

A nonzero term with $m\ge2$ requires $b_l\ge1/2$. By \eqref{eq:mult} there is at most one such
$S_l$ containing $V$, and it has multiplicity one there. Use the successive blow-ups of
\eqref{eq:echo} for this branch. Other effective components can only decrease the log
discrepancy, so the corresponding weights are at least those in $d_l(t)$. This proves
nonnegativity. By \eqref{eq:echo} and the calculation away from the $S_l$, we have $q_t(V)=0$
unless $V$ is a component of some $\operatorname{Sing}S_l$ or $S_l\cap S_{l'}$ with $l\ne l'$.
There are only finitely many such $V$.
\end{proof}

\subsection{The change in the number of centres}\label{ff:inclusive}

For a normal variety $P$ of dimension $n$, let $\rho(P)$ denote the rank of the span of divisor
classes in Borel--Moore homology $H^{\BM}_{2n-2}(P,\Q)$. We distinguish $\rho(P)$ from the rank
$r_{n-1}(P)$ of complete cycles in ordinary homology.

\begin{lem}\label{lem:rho}
If $P$ and $P'$ are normal varieties birational over a common base, projective over it, and
isomorphic on corresponding dense opens, then $\rho(P)-\rho(P')$ is the number of prime
divisors omitted from the open of $P$ minus the corresponding number for $P'$.
\end{lem}
\begin{proof}
For a projective birational morphism, proper pushforward is surjective on the indicated spans
by strict transform. Localization away from the exceptional image shows that the kernel is
spanned by the exceptional primes. They are independent. Indeed lift a relation to a
resolution, adding resolution-exceptional divisors by the same localization sequence. On the
smooth variety the resulting divisor has zero first Chern class by Poincar\'e duality. It is
exceptional over the target and numerically trivial there, so negativity in both signs makes it
zero. Apply this rank formula to the two morphisms from a common resolution. Prime divisors
present on both sides cancel.
\end{proof}

Take $Y=Y_i$ and $Y'=Y_{i+1}$ with the isomorphic opens of Lemma~\ref{ff:compat}, and let
$A,A'$ be their complements. The primes omitted on $S_l^\nu$ are precisely the primes lying
over codimension-two subvarieties contained in $A$. Thus Lemma~\ref{lem:rho} gives
\begin{equation}\label{eq:change-branch}
 \rho(S_l^\nu)-\rho((S_l')^\nu)
       =\sum_{V\subset A}r_{Vl}-\sum_{V'\subset A'}r_{V'l}' ,
\end{equation}
where the sums are over subvarieties of codimension two in the respective ambient varieties.

For $t=2$ we also need to compare the numbers of such $V$ and $V'$ themselves. We are then in
dimension five. Put
\[
               r(Y)=r_3(Y),\qquad
               b(Y)=\dim_\Q\Gr^W_6H^7(Y,\Q),
\]
where $W$ denotes Deligne's weight filtration.

\begin{lem}\label{ff:baseline}
If $n_A$ and $n_{A'}$ are the numbers of three-dimensional irreducible components of $A,A'$,
respectively, then
\[
                    n_A-n_{A'}=(r-b)(Y)-(r-b)(Y').
\]
\end{lem}
\begin{proof}
Write $r_A$ for the rank of the image of $H_6(A)\to H_6(Y)$. The complete three-dimensional
components give a basis of $H_6(A)$ of pure weight $-6$. This follows by localization in
Borel--Moore homology on removing a closed subset of dimension at most two so that the
remaining threefolds are smooth and disjoint. Hence $H^6(A)$ is pure of weight six. In the
sequence of mixed Hodge structures
\[
 H^6(Y)\longrightarrow H^6(A)\longrightarrow H^7(Y,A)
       \longrightarrow H^7(Y)\longrightarrow H^7(A)=0
\]
the first map has rank $r_A$ by duality of vector spaces. By strictness for the weight
filtration \cite[Theorem~2.3.5]{Del}, we obtain
\[
                 \dim\Gr^W_6 H^7(Y,A)=n_A-r_A+b(Y).
\]
The image of the span of complete threefolds in $H_6(Y,A)$ has dimension $r(Y)-r_A$.
Lemma~\ref{lem:pairs} identifies both this image and the relative cohomology with their
counterparts for $(Y',A')$. Subtraction gives the equality.
\end{proof}

\subsection{Stabilization of the count}

For $t<2$ put $c_t(Y)=0$. For $t=2$ put $c_2(Y)=r(Y)-b(Y)$. Define
\begin{equation}\label{eq:difficulty}
\begin{aligned}
 I_t(Y,C)={}&
      \sum_{\codim_Y c_Y(v)\ge3} w_t(2-a(v))
       +\sum_{\codim_Y V=2}q_t(V)\\
       &+\sum_l d_l(t)\rho(S_l^\nu)+c_t(Y).
\end{aligned}
\end{equation}
Lemmas~\ref{lem:high} and~\ref{lem:localcount} give finiteness and nonnegativity of the first
two sums. At $t=2$ we need the following estimate, proved in Section~\ref{sec:weight}.
\begin{lem}\label{ff:weight}
For a terminal fivefold $Y$,
\[
 b(Y)\le \#\{v\mid A_Y(v)=2,\ \codim_Y c_Y(v)=3\}.
\]
\end{lem}
Since $C$ is effective, each divisor on the right contributes one to the first sum of
\eqref{eq:difficulty} at $t=2$. In particular $I_2(Y,C)\ge r(Y)$.

\begin{proof}[Proof of Proposition~\ref{prop:count}]
Fix $t$. The integers $d_l(t)$ for the successive $Y_i$ are nonincreasing by
\eqref{eq:terminal}. After discarding a finite initial segment they are constant. Write
$\mathcal E$ for the common set of divisors exceptional over the $Y_i$. We claim that
\begin{equation}\label{eq:count-drop}
\begin{aligned}
 &I_t(Y_i,C_i)-I_t(Y_{i+1},C_{i+1})\\
 &\hspace{12mm}=\sum_{v\in\mathcal E}
       \bigl(w_t(2-A_i(v))-w_t(2-A_{i+1}(v))\bigr).
\end{aligned}
\end{equation}
On the isomorphic opens the subtractions in $q_t$ agree. At all but finitely many common
codimension-two centres, both $q_t$ vanish. The two total weights at any such centre therefore
agree. Since each individual weight is nonincreasing by \eqref{ff:strict}, each agrees as well.
On the complements, the change in the subtractions $\sum_l r_{Vl}d_l(t)$ cancels with the
change of the divisor ranks by \eqref{eq:change-branch}. For $t=2$ the change of the subtracted
ones cancels with the change of $c_2$ by Lemma~\ref{ff:baseline}. This proves
\eqref{eq:count-drop}, with only finitely many nonzero terms.

The integer on the left of \eqref{eq:difficulty} is bounded below. It follows that eventually
every summand on the right of \eqref{eq:count-drop} vanishes. For the finitely many extracted
divisors the indicators of $A_i(v)\le t$ stabilize by monotonicity, and all prime divisors on
$X_i$ have constant log discrepancy. This proves the first assertion.

If $i\ge i(t)$ and $A_i(v)>t$, then $A_i(v)\ge A_{i(t)}(v)>t$. Finiteness in bounded intervals
on this fixed model and on the finite initial segment gives a gap immediately to the right of
$t$ in $\Sigma$. In dimension five we can take $t=2$. For countability, every point below two
in $\overline{\Sigma\cap(0,2]}$ has an open interval on its right disjoint from the closure.
These intervals are pairwise disjoint, so choosing a rational in each proves the assertion.
\end{proof}

\section{Surfaces in the singular locus of a terminal fivefold}\label{sec:weight}

We prove Lemma~\ref{ff:weight}. Let $Y$ be a terminal fivefold and
$j\colon Y_{\reg}\hookrightarrow Y$ the inclusion of its smooth locus. Since $Y$ is regular in
codimension two, the irreducible components of $\operatorname{Sing}Y$ have dimension at most
two. For each two-dimensional component $C$ choose a connected smooth dense open $C^\circ$ on
which
\[
                   \mathscr V_C=(R^2j_*\Q)|_{C^\circ}
\]
is a local system. Put $\beta_C=\dim H_c^4(C^\circ,\mathscr V_C)$. Shrinking $C^\circ$ does not
change $\beta_C$, by localization in cohomology with compact supports.

For a curve in the singular locus of a terminal fourfold, Liu constructs divisors of log
discrepancy two from the analogous local system \cite[Lemmas~6.4--6.5 and Proposition~6.7]{LiuF}. In our case the stratum is a surface. Its codimension is still three,
so the general fibres of a resolution over this stratum have dimension at most two. We give the
argument, including the comparison between ordinary and compactly supported cohomology.

\subsection{The weight-six quotient}

\begin{lem}\label{lem:ic}
With the above notation,
\[
                       b(Y)\le \sum_C\beta_C.
\]
\end{lem}
\begin{proof}
Choose a projective resolution $f\colon V\to Y$ which is an isomorphism over $Y_{\reg}$.
Normalize the intersection complex $\ic_Y$ to restrict to $\Q[5]$ there. Since
$Rf_*\Q_V[5]$ restricts to $\Q[5]$ on $Y_{\reg}$, the decomposition theorem
\cite[Th\'eor\`eme~6.2.5]{BBD} gives $\ic_Y$ as a direct summand of $Rf_*\Q_V[5]$.
For the statement with rational coefficients see \cite[Theorem~1.6.2]{dC},
where the intersection complexes are unshifted. Choose the inclusion and the
projection to be the identity over $Y_{\reg}$. Let $G$ be the cone of
\[
             \Q_Y[5]\longrightarrow Rf_*\Q_V[5]\longrightarrow\ic_Y .
\]
In hypercohomology of degree two the first map is $H^7(Y)\to H^7(V)$. Since $V$ is smooth, the
weights of $H^7(V)$ are at least seven, also for nonproper $V$ \cite[Corollary~3.2.15]{Del}. Hence the
first map kills $W_6H^7(Y)$, independently of the choice of projection. The exact triangle
gives
\[
                   b(Y)\le \dim\mathbb H^1(Y,G).
\]

On a stratum of dimension $s$ in $\operatorname{Sing}Y$, the stalk cohomology of $\ic_Y$
vanishes in degrees $\ge -s$ by intermediate extension. The same bound holds for $G$, which is
supported on $\operatorname{Sing}Y$. In the hypercohomology spectral sequence a term
$H^p(Y,\mathcal H^q G)$ with $p+q=1$ and support of $\mathcal H^q G$ of dimension $s$ can
contribute only if
\[
                         p\le2s,\qquad q\le-s-1.
\]
Since $s\le2$, this forces $s=2$ and $(p,q)=(4,-3)$. The truncation description of the
intersection complex across a stratum of codimension three gives
\[
                 (\mathcal H^{-3}G)|_{C^\circ}=\mathscr V_C
\]
after shrinking $C^\circ$ \cite[\S\S2--3]{GM}.

To compare the ordinary cohomology in this spectral sequence with the compactly supported
groups defining $\beta_C$, let $\mathscr F$ be a constructible sheaf with support of dimension
$s$. Stratification shows that its Verdier dual $\mathbb D\mathscr F$ has cohomology in degrees
$\ge-2s$. View $\mathscr F$ on the closure of its support and let $a$ denote the inclusion of
the disjoint union of smooth dense strata $T$ of dimension $s$ where $\mathscr F$ is locally
constant. Dualizing the open-closed triangle gives an injection
\[
  \mathcal H^{-2s}\mathbb D\mathscr F
              \longrightarrow a_*\bigl((a^*\mathscr F)^\vee\bigr),
\]
since the remaining support has smaller dimension. By Verdier duality,
$H^{2s}(Y,\mathscr F)^\vee$ is the space of compactly supported sections of the sheaf on the
left. It injects into $\bigoplus_T H^0(T,(\mathscr F|_T)^\vee)$. By Poincar\'e duality the
dimension of the latter space is $\sum_T\dim H_c^{2s}(T,\mathscr F|_T)$. Taking
$\mathscr F=\mathcal H^{-3}G$ proves the assertion.
\end{proof}

\subsection{Line bundles on the resolution fibres}

Fix $C$ and shrink $C^\circ$ so that the scheme-theoretic fibres $V_x$ of $f$ over
$x\in C^\circ$ have dimension at most two and $\mathscr W=(R^2 f_*\Q)|_{C^\circ}$ is a local
system. This dimension bound follows from $\dim f^{-1}(C)\le4$. Restriction to the regular
locus gives a surjection
\begin{equation}\label{eq:punctured}
                      \tau\colon\mathscr W\twoheadrightarrow\mathscr V_C .
\end{equation}
Indeed the composition $\ic_Y\to Rf_*\Q_V[5]\to Rj_*\Q[5]$ is determined by its restriction to
$Y_{\reg}$ by adjunction. It induces an isomorphism in degree $-3$ on $C^\circ$ by the same
truncation formula.

We shall extend line bundles twice, first over the surface and then in the directions
transverse to it. The second extension needs an \'etale neighbourhood of a nonclosed point.

\begin{lem}\label{lem:line-extension}
Let $g\colon T\to P$ be a projective morphism of schemes of finite type over $\C$, and $x\in P$
a scheme point with $\dim T_x\le2$ and $H^2(T_x,\cO_{T_x})=0$. Finitely many given line bundles
on $T_x$ extend to the base change of $T$ to a common pointed \'etale neighbourhood
$(P',x')\to(P,x)$ with $\kappa(x')=\kappa(x)$.
\end{lem}
\begin{proof}
Put $R=\cO_{P,x}$ and let $\mathfrak m$ be its maximal ideal. On the successive thickenings
defined by $\mathfrak m^{n+1}$ the ideal of one thickening in the next is a quotient of a
finite sum of copies of $\cO_{T_x}$. Its second cohomology vanishes by the two assumptions on
$T_x$. The exact sequence of units for a square-zero extension therefore lifts each line bundle
successively. Grothendieck existence gives coherent sheaves over $\widehat R$
\cite[Theorem~5.1.4]{EGA}. They are invertible by completion along the closed fibre and
properness.

The map $R\to\widehat R$ is regular by excellence. By Popescu's theorem \cite[Tag 07GC]{Stacks}, $\widehat R$ is a filtered colimit of smooth $R$-algebras. The line bundles
descend to one of these algebras by finite presentation. The $\kappa(x)$-point induced by
reduction of $\widehat R$ lifts over the henselization of $R$ by smoothness. Pull back the line
bundles along this lift and descend them to a pointed \'etale neighbourhood. The construction
induces the identity on $\kappa(x)$.
\end{proof}

\begin{lem}\label{lem:norm}
After shrinking $C^\circ$ there are line bundles $L_1,\ldots,L_{\beta_C}$ on
$V\times_Y C^\circ$ such that
\[
                 \tau_x\bigl(c_1(L_j|_{V_x})\bigr),\qquad 1\le j\le\beta_C,
\]
are linearly independent for each closed $x\in C^\circ$.
\end{lem}
\begin{proof}
For any scheme point $x\in C^\circ$, rationality of the singularities gives $R^2 f_*\cO_V=0$.
By formal functions the inverse limit of the second cohomology groups of the structure sheaves
of the thickenings of $V_x$ is zero. The transition maps are surjective since the thickenings
have dimension at most two. Thus $H^2(V_x,\cO_{V_x})=0$.

At a closed point $x$, the exponential sequence and GAGA show that Chern classes of line
bundles span $H^2(V_x,\Q)$. Extend a finite spanning set of bundles by
Lemma~\ref{lem:line-extension}, applied over $C^\circ$, to a connected \'etale neighbourhood.
Their Chern classes give sections of the pullback of $\mathscr W$ by proper base change. They
span at $x$ on the chosen sheet, hence everywhere on the connected neighbourhood. After
shrinking the surface we obtain a finite \'etale cover on which $\mathscr W$ is constant.

Consequently the monodromies in \eqref{eq:punctured} are finite. The coinvariants of a fibre of
$\mathscr V_C$ have dimension $\beta_C$ by Poincar\'e duality. Averaging identifies this
dimension with that of the invariants and makes the map on invariants surjective. Lift an
invariant basis to invariant classes of $\mathscr W$. Up to integral multiples, each lift on
one fibre is the Chern class of a tensor product of powers of the extended bundles. Since the
class is invariant, the tensor product has the same first Chern class on all sheets over that
fibre. Taking the norm of the tensor product along the finite \'etale cover of the family
multiplies this class by the degree of the cover. The resulting line bundles on
$V\times_Y C^\circ$ have the asserted independence.
\end{proof}

\subsection{Degrees on the exceptional curves of a small modification}

\begin{proof}[Proof of Lemma~\ref{ff:weight}]
Apply Lemma~\ref{lem:line-extension} to $f$ at the generic point of $C$ and to the restrictions
of the $L_j$ of Lemma~\ref{lem:norm}. Shrinking the \'etale neighbourhood $\widetilde Y\to Y$
and $C^\circ$, we may assume that the inverse image of $C^\circ$ is isomorphic to $C^\circ$,
that this is the entire singular locus of $\widetilde Y$, and that the extended bundles agree
with $L_j$ over $C^\circ$. The first assertion uses equality of the generic residue fields. For
the last, spread out the isomorphisms on the generic fibre.

Let $g\colon Z\to\widetilde Y$ be a small projective $\Q$-factorialization
\cite[Corollary~1.4.3]{BCHM}. It is crepant, $Z$ is terminal, and $g$ is an isomorphism away
from $C^\circ$. The two models in the diagram
\[
\begin{tikzcd}[column sep=large]
 V\times_Y\widetilde Y\arrow[dr,"\widetilde f"']\arrow[rr,dashed]&&
 Z\arrow[dl,"g"]\\&\widetilde Y&
\end{tikzcd}
\]
agree over $\widetilde Y_{\reg}$. Choose rational sections of the extended line bundles on that
open. Denote by $D_j$ the closures on $Z$ of their divisors.

After further shrinking, every irreducible component $T_i$ of $\Exc g$ dominates $C^\circ$. It
has dimension three, since the map is small and its exceptional fibres have positive dimension.
Normalize the $T_i$ and take the Stein factorizations
\[
                           T_i^\nu\longrightarrow P_i\longrightarrow C^\circ.
\]
We may suppose that each $P_i\to C^\circ$ is finite \'etale and each $T_i^\nu\to P_i$ is flat
with geometrically integral curve fibres. Indeed the generic fibre is normal and its constant
field is the function field of $P_i$. The assertions follow by generic flatness and openness of
geometric integrality. Choose a fibre $\gamma_i$ for each $i$. Every integral curve contracted
by $g$ lies in some $T_i$. A curve over it in $T_i^\nu$ maps to a point of $P_i$ by finiteness
of $P_i\to C^\circ$, so is an entire fibre of $T_i^\nu\to P_i$. Degrees of line bundles are
constant in each family.

Suppose there are $m$ components $T_i$. We claim that the $\beta_C$ vectors
\[
                (D_j\cdot\gamma_1,\ldots,D_j\cdot\gamma_m)\in\Q^m
\]
are linearly independent, where degrees are computed after pullback to the normalized families.
Otherwise a nontrivial rational combination has a Cartier multiple $D$ such that $D\equiv_g0$.
Since $K_Z=g^*K_{\widetilde Y}$, both $D$ and $D-K_Z$ are $g$-nef. The latter divisor is
$g$-big by birationality, as in Lemma~\ref{ff:compat}. The pair $(Z,0)$ is klt and $g$ is
projective. Thus the relative base-point-free theorem \cite[Theorem~3.24]{KM}, with $a=1$,
shows that $\cO_Z(nD)$ is generated over $\widetilde Y$ for all sufficiently large $n$.
Fix such an $n$. The morphism $Z\to\mathbb P_{\widetilde Y}(g_*\cO_Z(nD))$ defined by
evaluation contracts every curve in each fibre of $g$, hence is constant on each connected
fibre. Its reduced image is proper, quasi-finite and birational over the normal variety
$\widetilde Y$, hence isomorphic to $\widetilde Y$. Restricting the tautological quotient
line bundle to this image gives a line bundle on $\widetilde Y$ whose pullback is $\cO_Z(nD)$.

Trivialize this line bundle near a closed point $x\in C^\circ$. On the complement of $C^\circ$
its Chern class is the same linear combination, up to a nonzero multiple, of the Chern classes
of the extended bundles. The morphism $\widetilde Y\to Y$ is a local analytic isomorphism at
$x$. Taking the stalk of $R^2j_*\Q$ gives a relation among $\tau_x(c_1(L_j|_{V_x}))$, contrary
to Lemma~\ref{lem:norm}.

Thus $m\ge\beta_C$. The generic points of the $T_i$ are smooth on $Z$, since they have
codimension two. Blowing up there gives $m$ distinct divisors with log discrepancy two over
$\widetilde Y$ and centre $C^\circ$. To descend them to $Y$, exhibit each divisor by
successively blowing up its centres and normalizing \cite[Lemma~2.45]{KM}. At each stage the
inverse images of $C^\circ$ agree under the \'etale base change, and blow-up and normalization
commute with that change. Hence the centres correspond at each stage. On a common dominating
model the $m$ divisors thus give $m$ distinct divisors over $Y$ centred at $C$, with log
discrepancies unchanged by \'etaleness.

Distinct surfaces $C$ give distinct centres. Summing and applying Lemma~\ref{lem:ic} proves the bound.
\end{proof}

\section{Local Cartier indices along the sequence}\label{ff:torus}

We return to the pairs $(X_i,B_i)$ of Section~\ref{ff:spectrum}. Write
\[
             B_i=\sum_{\nu=1}^q b_\nu B_i^\nu,\qquad b_\nu>0,
\]
where the $B_i^\nu$ are the strict transforms of the components of $B_0$. The coefficients form
a fixed vector $b$. We use the rational affine envelope of $b$, namely the smallest affine
subspace of $\R^q$ defined over $\Q$ which contains $b$.

\begin{prop}\label{prop:indices}
For every rational vector $b'$ in the rational affine envelope of $b$ there is a positive
integer $N=N(b')$ such that
\[
                N\Bigl(K_{X_i}+\sum_\nu b'_\nu B_i^\nu\Bigr)
\]
is Cartier for all $i$. In particular the set in \eqref{eq:finite-intro} is finite for every $R>0$.
\end{prop}

We prove the proposition using Theorem~\ref{th:opposite}, whose proof occupies
Section~\ref{ff:node}. We first express the local indices in terms of characters. The subgroup
of the torus that occurs in the argument may vary with both the model and the point.

\subsection{The characters on an index cover}

At a closed point $x\in X_i$, work on an affine neighbourhood where suitable positive multiples
of $K_{X_i}$ and all $B_i^\nu$ are principal. For each divisor $P$ in this list choose a
positive integer $m_P$ and an equality $m_P P=\divi(g_P)$ there. Normalize the neighbourhood in
the compositum of the fields obtained by adjoining $g_P^{1/m_P}$. The resulting map
$\pi\colon Y\to X_i$, with the open subset understood, is finite Galois with abelian group. It
is \'etale in codimension one. Indeed at a prime divisor the valuation of $g_P$ is divisible by
$m_P$, so the extension locally amounts to adjoining a root of a unit. Every $\pi^*P$ is
Cartier.

The underlying variety $X_i$ is klt. By the finite discrepancy formula
\cite[Proposition~5.20]{KM}, $Y$ is klt and $K_Y=\pi^*K_{X_i}$. In particular $Y$ is
Cohen--Macaulay with invertible canonical sheaf, hence Gorenstein. Choose $y$ over $x$. The
pullback action of its stabilizer on the fibres at $y$ of
\[
           \omega_Y,\quad \cO_Y(\pi^*B_i^1),\ldots,\cO_Y(\pi^*B_i^q)
\]
has image a finite subgroup $H_{i,x}$ of $\mathbb T=(\R/\Z)^{1+q}$, writing the characters
additively via $\theta\mapsto\exp(2\pi\sqrt{-1}\theta)$.

\begin{lem}\label{lem:char}
For $p\in\Z^{1+q}$ the Cartier index at $x$ of the Weil divisor
$p_0K_{X_i}+\sum_\nu p_\nu B_i^\nu$ is the order of the character $\theta\mapsto p\cdot\theta$
on $H_{i,x}$.
\end{lem}
\begin{proof}
Let $P$ be this divisor. The isomorphism
\[
        \omega_Y^{\otimes p_0}\otimes
             \bigotimes_\nu \cO_Y(\pi^*B_i^\nu)^{\otimes p_\nu}
                       \simeq \cO_Y(\pi^*P)
\]
on the \'etale locus is equivariant and extends by normality. If the stabilizer acts trivially
on the fibre, a nonzero vector there prescribes compatible vectors on the entire orbit. Lift
them to a section on the affine variety $Y$ and average over the Galois group. The averaged
section generates the line bundle over the fibre of $x$, hence over the inverse image of a
neighbourhood of $x$ by finiteness. The invariant sections are precisely the sections of
$\cO_{X_i}(P)$, by testing the orders of rational functions in codimension one. Thus the
generator descends. Conversely a generator downstairs pulls back to an invariant generator.
Apply this argument to every positive multiple of $P$.
\end{proof}

\begin{lem}\label{lem:angle}
For each nonzero $\theta\in H_{i,x}$ there exist a normalized divisorial valuation $v$ over
$X_i$ and an integer $l\ge1$ such that
\begin{equation}\label{ff:torus-est}
\begin{gathered}
             l A_{X_i,0}(v)\le d/2,\\
 \bigl(l A_{X_i,0}(v),-l v(B_i^1),\ldots,-l v(B_i^q)\bigr)
                   \equiv\pm\theta\pmod{\Z^{1+q}}.
\end{gathered}
\end{equation}
Here $v(B_i^\nu)$ is computed using a local equation of any Cartier multiple and dividing by
that multiple.
\end{lem}
\begin{proof}
Choose a stabilizer element $h$ mapping to $\theta$, let $r$ be its order, and take a component
$S$ of its fixed locus through $y$. The characters are constant along $S$. Choose $w$ from the
two valuations of Theorem~\ref{th:opposite} with $A_Y(w)=\min\{A_Y(w_+),A_Y(w_-)\}$. Then
$A_Y(w)\le rd/2$.

Restriction to the downstairs function field preserves the rational rank and residue
transcendence degree since the extension is finite. The restriction is therefore an integral
multiple of a normalized divisorial valuation $v$. The congruence for invariant functions in
Theorem~\ref{th:opposite} gives
\[
                     w|_{\C(X_i)}=rlv,\qquad l\in\Z_{>0}.
\]
By the finite discrepancy formula $A_Y(w)=rl A_{X_i,0}(v)$. For each $\nu$ choose a local
eigenvector generating $\cO_Y(\pi^*B_i^\nu)$ by averaging at $y$. Its inverse is a local
equation of $\pi^*B_i^\nu$ and has the opposite character. Taking a Cartier multiple downstairs
shows that the order of this equation at $w$ is $rl v(B_i^\nu)$. The congruences of the theorem
now give \eqref{ff:torus-est}, with one sign for all the coordinates.
\end{proof}

\subsection{A limit of finite subgroups}

\begin{proof}[Proof of Proposition~\ref{prop:indices}]
Fix a rational vector $b'$ as in the statement and choose $m>0$ such that $p=m(1,b')$ is
integral. If the indices in Lemma~\ref{lem:char} are unbounded for this $p$, choose models and
points $(i_j,x_j)$ so that the orders of $p$ on $H_j=H_{i_j,x_j}$ tend to infinity. The
nonempty closed subsets of the compact torus form a compact space for the Hausdorff metric.
Passing to a subsequence gives a limit $H_*$ of the $H_j$, which is a closed subgroup by
continuity of subtraction.

In fact $H_j\subseteq H_*$ for all large $j$. The images of $H_j$ in the quotient torus
$\mathbb T/H_*$ lie in arbitrarily small neighbourhoods of the identity. In coordinates modulo
one the box of radius $1/4$ contains no nontrivial subgroup, as is seen by taking multiples of
any nonzero coordinate.

Let $V_*=\Lie H_*\subseteq\R^{1+q}$. This is a subspace defined over $\Q$, since the identity
component of $H_*$ is a subtorus. For any sufficiently small $0\ne z\in V_*$ take lifts
$z_j\to z$ of nonzero elements of $H_j$. Apply Lemma~\ref{lem:angle} and write $v_j,l_j$ for
the resulting choices. If $d\le4$, then $l_j A_{X_{i_j},0}(v_j)\le2$. If $d=5$, take $s$ from
Proposition~\ref{prop:count} and choose $z$ small enough that eventually
\[
                    |(z_j)_0|<\min\{s,1/4\}.
\]
The number $l_j A_{X_{i_j},0}(v_j)$ is at most $5/2$ and differs from an integer by at most
$|(z_j)_0|$. It is therefore at most $2+s$. In dimension five we therefore have
\[
 A_{i_j}(v_j)\le l_j A_{i_j}(v_j)
           \le l_j A_{X_{i_j},0}(v_j)\le2+s .
\]
Apply the gap of Proposition~\ref{prop:count} to the first term, which is the log discrepancy
of a normalized valuation. We conclude that $A_{i_j}(v_j)\le2$ in every dimension under
consideration.

Let $\delta>0$ be the common lower bound for the log discrepancies from
Section~\ref{sec:reduction}. Then $l_j\le d/(2\delta)$, and
\[
             0\le l_j b_\nu v_j(B_{i_j}^\nu)\le d/2 .
\]
Thus the integral translations in \eqref{ff:torus-est} range over a finite set independent of
$z$. Passing to a subsequence for the fixed $z$, we may fix the sign, the integer $l=l_j$, and
the translation $n\in\Z^{1+q}$. Pairing with $(1,b)$ gives
\begin{equation}\label{eq:torus-linear}
        l A_{i_j}(v_j)=\pm (1,b)\cdot z_j+n_0+\sum_\nu b_\nu n_\nu .
\end{equation}
The right side of \eqref{eq:torus-linear} converges. By Proposition~\ref{prop:count} the limit
on the left belongs to $l\overline{\Sigma\cap(0,2]}$, a countable set. As $z$ varies, all the
resulting values of $(1,b)\cdot z$ therefore lie in one countable set. A nonzero linear form on
$V_*$ takes an interval of values on a ball. Hence $(1,b)$ annihilates $V_*$.

Write $(1,b)\cdot z=0$ for each member $z$ of a rational basis of $V_*$. The equations in $b$
so obtained have rational coefficients, so they hold for $b'$ as well. Consequently $p$ is
trivial on the identity component of $H_*$ and factors on $H_*$ through the finite group of
components. This contradicts the orders of $p$ on $H_j\subseteq H_*$. Lemma~\ref{lem:char} and
a common multiple of the bounded indices give the asserted Cartier multiple at all closed
points, hence everywhere.

It remains to pass from rational vectors to $b$. By the uniform rational polytope theorem
\cite[Theorem~5.6]{HLS} there are rational vectors $b^{(a)}$ in the rational affine envelope
and fixed positive weights $\beta_a$ such that
\[
         b=\sum_a\beta_a b^{(a)},\qquad\sum_a\beta_a=1,
       \qquad \Bigl(X_i,\sum_\nu b_\nu^{(a)}B_i^\nu\Bigr)
                 \text{ is lc for every }i,a.
\]
For $q=0$ take the empty vector with weight one. In our setting the assertion also follows from
\cite[Theorem~1.6]{Nak}. Choose a basis $1,r_1,\ldots,r_c$ of the rational span of $1$ and the
$b_\nu$, with $r_j>0$. Express the $b_\nu$ by rational linear forms in this basis. If $c=0$ the
vector is rational. Otherwise we apply Nakamura's theorem to the $\Q$-Gorenstein varieties
$X_i$ and the $\Q$-Cartier prime divisors $B_i^\nu$. It allows us to vary $r_c$ in a fixed
interval about its value while preserving log canonicity on all the models. Interpolating
between two rational numbers on either side reduces the assertion to two coefficient vectors
expressed in the shorter basis. We repeat the argument for both vectors. This preserves all
rational affine relations.

Take a common Cartier multiple $N$ for the resulting finite list of adjoints. Their log
discrepancies belong to $\frac1N\Z_{\ge0}$. Write $A_i^{(a)}(v)$ for these log discrepancies.
The equality
\[
                   A_i(v)=\sum_a\beta_a A_i^{(a)}(v)
\]
shows that $A_i(v)\le R$ implies $0\le A_i^{(a)}(v)\le R/\beta_a$ for each $a$. Each interval
contains only finitely many points of $\frac1N\Z$. This proves the finiteness of
\eqref{eq:finite-intro}.
\end{proof}

\section{Spaces of disks and specialization}\label{ff:disks}

We now turn to the two local assertions in the introduction. In both problems we use a finite
morphism to affine space and record where the projected disk meets a divisor containing the
branch locus. The polynomial whose roots are these points of intersection is allowed to vary.
At a fixed root the dimension of the space of truncated disks is computed on a resolution. When
several roots come together, the dimension estimate we need goes in the other direction.

We follow \cite[Definitions--Lemmas~3.4--3.5, Proposition~4.3 and Lemma~4.7]{LiuS}. We give the
construction for $\Q$-Gorenstein klt varieties, since the index covers in
Section~\ref{ff:torus} need not be $\Q$-factorial. In this section a disk on $X$ is a morphism
$\Spec k[[z]]\to X$ for an algebraically closed extension $k$ of $\C$. We compute local
dimensions at geometric points after extending scalars to the algebraically closed coefficient
field.

\subsection{Recovering a disk from its projection}\label{sec:recovery}

Let $X$ be normal affine, $\Q$-Gorenstein and klt of dimension $2\le d\le5$. We work on an
affine neighbourhood where some $m_0 K_X$ is principal. Choose a finite projection
$\pi\colon X\to\A^d$ with coordinates $y=(y_1,\ldots,y_d)$, and a regular function $\rho$ with
$\divi(\rho)=m_0 R(\pi)$, where $R(\pi)$ is the ramification divisor. Let $\vartheta\in\cO(X)$
be a primitive element for $\C(X)/\C(y)$, and let $P(y,T)$ be its monic minimal polynomial.
Write $P_T$ for the derivative with respect to $T$.

Choose a nonzero multiple $\Delta(y)$ of the discriminant of $P$ vanishing on
$\pi(\operatorname{Sing}X)$. We may multiply by norms to make its pullback divisible by $\rho$
and by any finite list of nonzero regular functions on $X$. We also write $\Delta$ for this
pullback. We have
\begin{equation}\label{eq:primitive}
 \Delta\in(P,P_T)\subset\C[y,T],\qquad
 \Delta\,\cO(X)\subseteq\C[y,\vartheta],\qquad
 \Delta/P_T(y,\vartheta)\in\cO(X).
\end{equation}
The first inclusion follows from the resultant. For the second, express each regular function
in the power basis of $\vartheta$ by means of the trace pairing. The traces lie in $\C(y)$ and
are integral over the integrally closed ring $\C[y]$, and the determinant of the pairing is the
discriminant. The last assertion follows by evaluation of the first at $\vartheta$. Thus over
$\Delta\ne0$ the hypersurface $P=0$ identifies with $X$ and the projection is \'etale.

Fix $N\ge5$. For each $\ell\ge1$ let $\cM_\ell$ be the reduced scheme parametrizing a monic
polynomial $Q(z)$ of degree $\ell$ and $d+1$ residues $y,T$ modulo $Q^N$ satisfying
\begin{equation}\label{ff:res}
 Q\mid\Delta(y),\qquad \Delta(y)/Q\bmod Q\text{ is a unit},\qquad
 P(y,T)=0\bmod Q^N .
\end{equation}
These are locally closed conditions in the coefficients, by monic division. A disk $\alpha$ of
$\Delta$-order $\ell$ gives a point $q(\alpha)$ with $Q=z^\ell$ by reduction of
$\pi\alpha,\vartheta\alpha$ modulo $z^{N\ell}$. We use the same integer $N$ for all degrees
arising in one comparison.

Let $c$ be a root of multiplicity $l$ of $Q$. Put $t=z-c$ and $m=Nl$. Choose series
representatives of $y,T$ at $c$. Equations \eqref{ff:res} and \eqref{eq:primitive} give
\[
               \ord_t\Delta(y)=l,\qquad p=\ord_t P_T(y,T)\le l .
\]
For the chosen lift of $y$ there is a unique exact root of $P$ in $T+t^{m-p}k[[t]]$. Indeed
substitute $T+t^{m-p}Z$ in $P$ and divide by $t^m$. The resulting equation in $Z$ has
invertible linear coefficient and its higher coefficients are divisible by $t^{m-2p}$. Hensel's
lemma applies. Conversely, adding arbitrary terms of orders $m-p,\ldots,m-1$ to an exact root
preserves the congruence modulo $t^m$. Thus for a fixed $y$ the choices of $T$ at this root
form a finite union of affine spaces, with $p$ free coefficients for each solution with
derivative of order $p$. The exact root gives a point of $X$ over $k((t))$. Properness of $\pi$
extends it uniquely to a disk $\alpha_c$ on $X$.

\begin{lem}\label{lem:recover}
For $g\in\cO(X)$ the residues of $\alpha_c^*g$ modulo $t^{(N-2)l}$ at all the roots are
determined by $Q,y,T$. They define a regular section $g_{\rm jet}$ of the algebra of residues
modulo $Q^{N-2}$ on $\cM_\ell$. If $g$ divides $\Delta$ on $X$, then $\sum_c\ord_t\alpha_c^*g$
is locally constant on $\cM_\ell$.
\end{lem}
\begin{proof}
Write $\Delta g=H_g(y,\vartheta)$ as in \eqref{eq:primitive}. Replacing $T$ by the exact root
changes $H_g(y,T)$ by a multiple of $t^{m-p}$. In particular $Q\mid H_g(y,T)$ and
\[
             g_{\rm jet}=\frac{H_g(y,T)}Q
                  \left(\frac{\Delta(y)}Q\right)^{-1}\bmod Q^{N-2}.
\]
The error after division has order at least $m-p-l\ge(N-2)l$. These congruences hold in each
full truncated local algebra, including its nilpotents. By the Chinese remainder theorem they
hold in every geometric fibre of the algebra modulo $Q^{N-2}$. Monic division and inversion of
a unit in a finite free algebra are regular operations. Since the parameter scheme is reduced,
the coefficient identities in the monic basis hold on the whole scheme. This also proves
independence of the presentation of $\Delta g$ and compatibility with addition and
multiplication.

For $g\mid\Delta$ the corank of multiplication by $g_{\rm jet}$ modulo $Q^2$ is
$\sum_c\ord_t\alpha_c^*g$. Indeed the summand at $c$ has length
$\dim_k k[[t]]/(t^{2l},\alpha_c^*g)$, and $\ord_t\alpha_c^*g\le l$. This corank and the
corresponding corank for $\Delta/g$ are upper semicontinuous. Their sum is $\ell$, so both are
locally constant.
\end{proof}

At a root $c$ write $p_c=p$ and $J_c=(\ord_t\alpha_c^*\rho)/m_0$. The preceding lemma applied
to $P_T(y,\vartheta)$ and $\rho$ shows that
\begin{equation}\label{eq:Dell}
                  D_\ell=dN\ell+\sum_c(p_c-J_c)
\end{equation}
is locally constant. On $Q(0)=0$ we have a morphism $\ev_0$ to $X$ by evaluating the recovered
jets at zero. We may also impose closed conditions $\ord_0(g)\ge r_g$ for specified
$g\mid\Delta$ and $r_g\le N-2$. We denote the resulting marked space by $\cM_\ell^\bullet$.

\subsection{Collision of roots}

\begin{lem}\label{ff:collision}
Let $\Spec k[[s,z]]\to X$ be a wedge whose special disk $\alpha$ has finite positive
$\Delta$-order $\ell$. Write the pullback of $\Delta$ as a unit times a distinguished
polynomial $Q(z)$ over $k[[s]]$. Let $c_i$ be the distinct geometric generic roots of $Q$, with
multiplicities $l_i$, and write $\alpha_i$ for the corresponding disks in the parameter
$z-c_i$. Then
\begin{align*}
 D_\ell(q(\alpha))&=\sum_i D_{l_i}(q(\alpha_i)),\\
 \dim_{q(\alpha)}\cM_\ell&\ge\sum_i\dim_{q(\alpha_i)}\cM_{l_i}.
\end{align*}
If $c_0=0$ and $\alpha_0$ satisfies the specified lower bounds on the orders at zero, the
dimension inequality also holds with $\cM_\ell$ and $\cM_{l_0}$ replaced by the fibres of
$\ev_0$ on the marked spaces over $\alpha(0)$ and $\alpha_0(0)$, respectively.
\end{lem}
\begin{proof}
Weierstrass division of the coordinates by $Q^N$ gives a morphism $\Spec k[[s]]\to\cM_\ell$,
hence a section of the constant family over the trait. The unit condition can be checked on the
special fibre. After $s=r^b$ for some $b>0$, all $c_i$ belong to $rk[[r]]$. We may first
substitute $z=c_i+t$ in $k[[r,t]]$ and then extend coefficients to $\overline{k((r))}$. The
residues at these roots are those of the $\alpha_i$. The first equality follows from
Lemma~\ref{lem:recover}. In the marked case the order conditions are closed, so the section
lies in the marked space.

Over the geometric generic field translate the polynomial variable in the $i$-th model by
$c_i$. In the product take the open set where the resulting variable monic polynomials $Q_i$
are pairwise coprime. Multiply them and interpolate the residues modulo the $Q_i^N$. This
defines a morphism to $\cM_\ell$ since all the resultants used for interpolation are
invertible. The unit condition is preserved since
\[
       \frac{\Delta(y)}{\prod_j Q_j}
           \equiv\frac{\Delta(y)}{Q_i}
                       \left(\prod_{j\ne i}Q_j\right)^{-1}\pmod{Q_i}.
\] In the marked case take the indicated evaluation fibre for the zeroth factor and require the
other factors to be nonzero at zero. Interpolation preserves the recovered jets at zero to the
required order.

The morphism is quasi-finite. A monic polynomial has only finitely many factorizations of the
specified degrees into monic polynomials, and reduction then recovers every residue. The
product of components of largest local dimension through the specified points meets the coprime
open in their tuple. Its image closure has dimension equal to the sum in the lemma and contains
the geometric generic point of the section.

For the marked spaces, first base change $\ev_0$ by the trait of centres obtained by
restricting the wedge to $z=0$. For the unmarked spaces use the constant family over the trait.
In either case upper semicontinuity of local fibre dimension along the section gives the
required inequality. Equivalently, after finite extension one can take the reduced closure of a
geometric generic component through the section point. The closure contains the special point
of the section, is flat over the discrete valuation ring by torsion freeness, and cutting by
the uniformizer gives the inequality.
\end{proof}

\subsection{The dimension at one root}\label{ff:fixed-root}

Let $f\colon V\to X$ be a projective log resolution of $\Delta=0$ which is an isomorphism off
that divisor. For each component $G_i$ of the reduced inverse image put
\[
       d_i=\ord_{G_i}\Delta,\qquad A_i^0=A_X(G_i),\qquad
       e_i=\ord_{G_i}\Jac(\pi f)=\ord_{G_i}(\rho)/m_0+A_i^0-1 .
\]
The last equality follows by pulling back the coordinate volume form. The Jacobian has no other
divisorial components. Choose $N\ge5$ such that $e_i\le(N-2)d_i$ for all $i$.

\begin{lem}\label{lem:fixed-size}
Fix the position of a root of multiplicity $l$ and put $m=Nl$. Prescribe orders $k_i\ge0$ along
$G_i$ with $\sum_i k_i d_i=l$. Restrict the centre of the lifted disk to a nonempty smooth
locally closed subset of codimension $b$ in the corresponding stratum. The dimension of the
image in the space of residues at this root, including the free coefficients of $T$, is
\begin{equation}\label{ff:root-size}
                   dm+p-J-\sum_i k_i A_i^0-b .
\end{equation}
Here $p$ and $J$ are the orders defined above at this root. If $X$ is canonical, the
contribution with the root position allowed to vary is at most $dm+p-J$.
\end{lem}
\begin{proof}
The prescribed jets modulo $t^m$ on $V$ form a smooth space of dimension $dm-\sum_i k_i-b$.
This follows in \'etale coordinates adapted to the components. Both $p$ and $J$ are determined
by the $k_i$ since $P_T$ and $\rho$ divide $\Delta$. Consider the map
\[
        (\gamma,w)\longmapsto
        \bigl((\pi f)(\gamma),(\vartheta f)(\gamma)+w\bigr),
            \qquad w\in t^{m-p}k[t]/(t^m).
\]
Smoothness extends each lifted jet to a disk. Conversely the lifting of an exact root to $X$,
followed by properness of $f$, shows that the map gives all the residues of this type.

The differential of the first entry on the full space of jets has kernel of dimension
$e=\sum_i k_i e_i$. Indeed the elementary divisors of the Jacobian matrix over $k[[t]]$ have
orders summing to $e<m$. Reduction modulo $t^m$ gives the assertion by Smith normal form. Every
vector in that kernel vanishes modulo $t^{m-e}$, and $m-e\ge2l$. Thus the kernel preserves the
centre and the contact orders. Differentiating $P$ shows that the resulting variation of
$\vartheta$ is killed by $P_T$ modulo $t^m$, so it can be cancelled uniquely by a variation of
$w$. The full differential has the same kernel dimension $e$. Generic rank in characteristic
zero gives image dimension
\[
             dm-\sum_i k_i-b+p-e=dm+p-J-\sum_i k_iA_i^0-b .
\]
For $X$ canonical, some $k_i$ is positive and every $A_i^0\ge1$. Varying the position adds at
most one to the dimension.
\end{proof}

To obtain a lower bound at an arbitrary point of the unmarked space, we impose a divisibility
condition on the exceptional orders. We state it here for both applications. The proof in
Appendix~\ref{ff:unmarked} uses the construction of \cite[Proposition~6.1]{LiuS} with a small
final model over $X$.

\begin{prop}\label{ff:rawdisk}
Let $X,\pi,\Delta$ be as in Section~\ref{sec:recovery}, and let $V\to X$ be a projective
resolution, isomorphic off $\Delta=0$, with simple normal crossings exceptional divisor. There
exist positive integers $M_i$ indexed by its exceptional components $E_i$ with the following
property. Let $k/\C$ be any algebraically closed extension and let $\alpha$ be a disk over $k$
of finite positive $\Delta$-order $\ell$. If its lift to $V$ has order divisible by $M_i$ along
each $E_i$, then for every $N\ge5$
\begin{equation}\label{ff:unmarked-est}
                        \dim_{q(\alpha)}\cM_\ell\ge D_\ell(q(\alpha)).
\end{equation}
Equivalently, the disk on $V$ is required to lift to the separate root stack of the $E_i$ with
orders $M_i$.
\end{prop}

\subsection{Specialization from a curve to a closed point}\label{ff:spec}

\begin{proof}[Proof of Proposition~\ref{th:spec}]
We first assume that $X$ is $\Q$-factorial and terminal as a variety and that $(X,B)$ is klt.
The assertion on a smooth curve is immediate, so take $\dim X\ge2$. Let $C\subset X$ be an
irreducible curve and $x\in C$ a closed point. Put
\[
                    a=m_{X,B}(C),\qquad \beta=m_{X,B}(x).
\]
We show that $\beta\le a+1$ by comparing dimensions of evaluation fibres, following \cite[\S9.1]{LiuS}.

Shrink around $x$ and choose $m_0$ also making $m_0 B_i=\divi(h_i)$ for the prime components of
$B=\sum b_iB_i$. Choose $\Delta$ divisible by the $h_i$ upstairs and vanishing on $\pi(C)$. On
$f\colon V\to X$ resolve $\Delta$ and principalize the ideals of $C$ and $x$. A valuation with
centre $C$ has positive order along some $G_j$ mapping onto $C$, because the inverse image
ideal of $C$ is invertible. By \eqref{ff:excess} its log discrepancy is at least that of $G_j$.
Thus a component $G_0$ dominating $C$ computes $a$. The same argument applies to $x$.

Write $r_i=\ord_{G_0} h_i$ and $v_C=\sum_i b_i r_i/m_0$. Then $A_0^0=a+v_C$. Choose one $N$
satisfying the bounds of Lemma~\ref{lem:fixed-size} and $r_i\le N-2$ for all $i$. On the marked
spaces impose the lower bounds $\ord_0(h_i)\ge r_i$.

In the fibre of $\ev_0$ over $x$, the lifted disk at the marked root has positive order on some
component mapping to $x$. If its orders are $k_{0j}$, we get
\[
 \sum_j k_{0j} A_j^0
    =\sum_j k_{0j} A_{X,B}(G_j)
          +\frac{1}{m_0}\sum_i b_i\ord_0(h_i)
    \ \ge\ \beta+v_C .
\]
Every other root contributes at most $dNl+p-J$, including its position, by terminality and
Lemma~\ref{lem:fixed-size}. For fixed $\ell$ there are only finitely many multiplicity and
contact types. Stratifying the allowed centres and using Chinese remainders gives the local
upper bound $D_\ell-\beta-v_C$ for this fibre. Now consider a disk transverse to $G_0$ at a
point above $\eta_C$, away from the other $G_j$ and where $G_0\to C$ is smooth. For its
projection the only root is the marked root. The local dimension of the geometric evaluation
fibre there is at least $D_{d_0}-a-v_C-1$. Indeed the condition on the centre has codimension
one in the stratum of $G_0$, and the family in \eqref{ff:root-size} passes through the
specified residue.

To compare the two bounds choose a trait $\tau\colon\Spec\C[[s]]\to G_0$ above a branch of $C$
at $x$, with generic point in the indicated open. For existence, complete the local ring of the
normalization of $C$ at a point above $x$. A closed point of the good open of the generic fibre
of $G_0$ over this complete fraction field gives a finite extension. Its valuation ring is
$\C[[s]]$ for a uniformizer $s$. Properness over $C$ extends the point to the trait.

At $\tau(0)$ take regular parameters $u_0,u_j$ defining the components $G_0,G_j$ through the
point, together with complementary parameters. For every such $j\ne0$ let $M_j$ be as in
Proposition~\ref{ff:rawdisk} if $G_j$ is exceptional, and let $M_j=1$ otherwise. After finite
base change write $\tau^*u_j=a_j(s)^{M_j}$ with $0\ne a_j(s)\in s\C[[s]]$. Define a wedge on
$V$ by
\[
           u_0=z,\qquad u_j=(a_j(s)+\lambda_jz)^{M_j}\quad (j\ne0),
\]
leaving the complementary parameters at their values on $\tau$. Choose the nonzero constants
$\lambda_j$ so the series $-a_j/\lambda_j$ are distinct. The Weierstrass polynomial of the
pullback of $\Delta$ is
\[
                   Q=z^{d_0}\prod_{j\ne0}(z+a_j/\lambda_j)^{M_jd_j}.
\]
On the geometric generic fibre the disk $\alpha_0$ at zero is transverse to $G_0$, with centre
downstairs a geometric generic point $y_C$ of $C$. Each other disk $\alpha_j$ meets just $G_j$,
with order $M_j$. Thus the latter disks satisfy Proposition~\ref{ff:rawdisk}. The special disk
$\alpha$ has centre $x$. The monomial expressions for the $h_i$ give the required lower orders
at zero throughout the wedge.

Put $\ell=\deg Q$ and evaluate each function in \eqref{eq:Dell} at the corresponding residue.
By Lemma~\ref{ff:collision} for the marked spaces,
\[
\begin{aligned}
   D_\ell-\beta-v_C
      &\ge \dim_{q(\alpha)}\ev_0^{-1}(x)\\
      &\ge \dim_{q(\alpha_0)}\ev_0^{-1}(y_C)
                    +\sum_{j\ne0}\dim_{q(\alpha_j)}\cM_{M_jd_j}\\
      &\ge D_{d_0}-a-v_C-1+\sum_{j\ne0}D_{M_jd_j}\\
      &=D_\ell-a-v_C-1 .
\end{aligned}
\]
This proves $\beta\le a+1$.

For $W\subsetneq Z$ take a general closed $x\in W$. Cut $Z$ by $\dim Z-1$ general hypersurfaces
through $x$ and take an irreducible curve through $x$ in the intersection. The curve meets the
dense open on which the closed-point minimum of $X$ along $Z$ is constant, since its complement
cuts down to dimension at most zero. Lemma~\ref{lem:generic} gives $m_{X,B}(Z)+\dim Z$ as the
general closed-point value on this curve and $m_{X,B}(W)+\dim W$ as the value at $x$. The curve
case gives \eqref{ff:lsc}.

Finally let $(X,B)$ be any $\Q$-factorial klt pair. Take one crepant terminalization
$f\colon (X',B')\to(X,B)$ as in \eqref{eq:terminal}. For $Z\ne X$, take the centre $Z'$ on $X'$
of a divisor computing $m_{X,B}(Z)$. Every divisor centred at $Z'$ has centre $Z$ downstairs,
so $m_{X',B'}(Z')=m_{X,B}(Z)$ by crepancy. For $Z=X$ use $Z'=X'$. By proper surjectivity and
fibre dimension some component $W'$ of the inverse image of $W$ in $Z'$ dominates $W$ and has
dimension at least $\dim Z'+\dim W-\dim Z$. Consequently
\[
 m_{X,B}(W)\le m_{X',B'}(W')
 \le m_{X',B'}(Z')+\dim Z'-\dim W'
 \le m_{X,B}(Z)+\dim Z-\dim W .
\]
This proves the proposition.
\end{proof}

\section{Cyclic actions on the two branches of a node}\label{ff:node}

We prove Theorem~\ref{th:opposite}. Put $k=\dim S$. On a smooth variety one can read the two
valuations from the normal representation at the generic point of $S$, as in the example in the
introduction. On a resolution, a normal parameter defining an exceptional divisor contributes
its log discrepancy to the calculation. We have to choose the centres and orders on the
resolution so that the sum of the two resulting log discrepancies is at most $r(d-k)$.

Consider the family $uv=s^L$ with $h^*u=\zeta u$, $h^*v=\zeta^{-1}v$ and $h^*s=s$. Over $s\ne0$
every orbit has length $r$. We will construct a map from this family to $Y$ for which the disks
at the generic roots satisfy the divisibility conditions of Proposition~\ref{ff:rawdisk}. It
will then suffice to count one disk per orbit. On $s=0$ there is one fixed point on each branch
of the normalization. Their contribution will be computed by the equivariant version of
Lemma~\ref{lem:fixed-size}.

\subsection{The projection and the two resolutions}

Work on an invariant affine neighbourhood of a general point of $S$. Choose a generator
$\omega$ of $\omega_Y$ of character $\zeta^\kappa$ by averaging and shrinking. Noether
normalization of the quotient by $\langle h\rangle$ gives an invariant finite projection
$\pi\colon Y\to\A^d$. In Section~\ref{ff:disks} take $m_0=1$ and
\[
                 \rho=\pi^*(dy_1\wedge\cdots\wedge dy_d)/\omega .
\]
Then $h^*\rho=\zeta^{-\kappa}\rho$.

Choose $\vartheta$ regular, of character $\zeta^j$ with $0<j<r$ and $\gcd(j,r)=1$, and
primitive over $\C(y)$. To see that this is possible, put $K=\C(y)$,
$F=\C(Y)^{\langle h\rangle}$. Kummer theory gives a faithful eigenvector $\vartheta_0$
generating $\C(Y)/F$. We may choose $c\in F$ such that $c^r\vartheta_0^r$ generates $F/K$.
Indeed, for each pair of distinct $K$-embeddings of $F$ the condition that the two images agree
is a proper algebraic condition on $c$ in a finite-dimensional $\C$-space containing $1$ and
elements separating all the pairs. For each pair test $c=1+tf$ with $f$ separating it.
Multiplication of $c\vartheta_0$ by a nonzero element of $\C[y]$ clears denominators without
changing either property. The minimal polynomial satisfies
\[
                   P(y,T)=P_0(y,T^r).
\]
In choosing $\Delta$ as in \eqref{eq:primitive}, include the image of the fixed locus in its zero set.

First fix an equivariant projective log resolution $W\to Y$ of $\Delta=0$, isomorphic over
$\Delta\ne0$. By barycentric subdivision of the simple normal crossings divisor we may assume
that the components through any fixed point are separately invariant. Indeed the components
meeting at a point after subdivision correspond to a flag of faces of different dimensions. The
subdivision can be made equivariantly by blowing up disjoint strata at each stage.

Stratify the fixed locus on $W$ according to the components of the divisor through the point,
taking connected components and recording the characters on the normal spaces. These strata are
smooth. Locally one can choose regular parameters which are eigenvectors, including equations
of the invariant components, by projecting to the eigenspaces in lifts of a cotangent basis.
The fixed locus is defined by the parameters of nonzero character. Choose a dense smooth open
$S^\circ\subset S$ missing all other fixed components and the closures of the images in $S$ of
nondominating strata. By generic smoothness we can require that each remaining stratum over
$S^\circ$ be smooth over it and that $S^\circ\to\pi(S)$ be \'etale onto an open in the smooth
locus of the image.

Now choose a closed point $y_0\in S^\circ$. Take a second equivariant projective log resolution
$f\colon V\to Y$ of $\Delta=0$, also principalizing the ideal of $y_0$ and isomorphic over
$\Delta\ne0$. Make the same subdivision on $V$. The reduced fibre over $y_0$ is a simple normal
crossings divisor. We use $V$ to construct a family through $y_0$, and $W$, chosen before
$y_0$, to compute the dimensions as the centres vary in $S^\circ$.

\begin{lem}\label{ff:fixed}
There is an $h$-fixed point $z_0$ on the reduced fibre of $V$ over $y_0$.
\end{lem}
\begin{proof}
Write $P$ temporarily for this fibre. Since $Y$ has rational singularities, $Rf_*\cO_V=\cO_Y$.
The fibre $P$ is connected and $H^i(P,\cO_P)=0$ for $i>0$ by \cite[Lemma~2.5]{MS}. In the
complex case, one can see the vanishing by representing classes in $H^i(P,\C)$ over the inverse
image of a small analytic neighbourhood, using proper base change. Their images in coherent
cohomology vanish upon Stein shrinking by rationality and comparison for proper direct images.
The map $H^i(P,\C)\to H^i(P,\cO_P)$ is surjective by Hodge theory for a proper simple normal
crossings variety.

Thus the Lefschetz number of $h$ on $\cO_P$ is one. If $h$ had no fixed point, compute the same
number using the alternating resolution of $\cO_P$ by the structure sheaves of the smooth
intersections of components. Summands permuted nontrivially have trace zero. On an invariant
intersection the holomorphic Lefschetz formula gives zero, since the action there has no fixed
point. This is a contradiction.
\end{proof}

\subsection{An equivariant map from a smoothing of the node}

At the point $z_0$ of Lemma~\ref{ff:fixed} choose eigenparameters $z_i$ of characters
$\zeta^{t_i}$, including equations of the components of the reduced inverse image of $\Delta=0$
through $z_0$. For parameters defining exceptional components use the integers $M_i$ of
Proposition~\ref{ff:rawdisk} for $V\to Y$. Set $M_i=1$ on all other parameters. Choose a
positive common multiple $L$ of the $M_i$ and positive integers $a_i,b_i$ with
\[
                  a_i\equiv t_i\pmod r,\qquad
                  a_i+b_i\equiv0\pmod{rM_i}.
\]
Embed $\mathcal A=\C[[s,u,v]]/(uv-s^L)$ in $\C[[\xi,\eta]]$ by
\[
                    u=\xi^L,\qquad v=\eta^L,\qquad s=\xi\eta.
\]
The substitutions
\begin{equation}\label{eq:binomial}
            z_i=\bigl(\xi^{La_i/M_i}+\lambda_i\eta^{Lb_i/M_i}\bigr)^{M_i},
                        \qquad \lambda_i\in\C^* ,
\end{equation}
define an equivariant morphism $\Spec\mathcal A\to V$. Indeed the difference of the two
exponents in the term using the second summand $q$ times equals
\[
                         L\bigl(a_i-q(a_i+b_i)/M_i\bigr).
\]
After removing a power of $s$ the remaining monomial is a power of $u$ or $v$ of character
$\zeta^{t_i}$. The two special disks have finite positive $\Delta$-orders, since $\Delta$ is a
monomial times a unit in the component equations. On $s\ne0$ the auxiliary cover adjoining
$\xi,\eta$ is \'etale. Thus \eqref{eq:binomial} supplies the required roots of the exceptional
equations on the geometric disks of the generic fibre.

The two special orders of $\Delta$ are multiples $ra,rb$ of $r$ by invariance. Write $p_+,p_-$
for the orders of $P_T$ and $J_+,J_-$ for those of $\rho$ on the two disks. Take $C_0$ at least
the maximum of the ratios $e_i/d_i$ of Section~\ref{ff:fixed-root} on both resolutions. Fix a
single $N\ge5$ with
\begin{equation}\label{eq:N}
                       N>C_0+d(r-1)+r+3 .
\end{equation}

\subsection{The space of residues on the family}

Write $U=u^r$ and $V'=v^r$ in this calculation. The invariant equation of the moving divisor
will have the form
\begin{equation}\label{eq:Qnode}
 Q=U^a+\sum_{i=0}^{a-1}q_iU^i+
                   \sum_{i=1}^b q'_i(V')^i,\qquad q'_b\ne0 .
\end{equation}
Let $R=\C[s,(q_i),(q'_i),1/q'_b]$, $A=R[u,v]/(uv-s^L)$, and $A_n=A/(Q^n)$ for $n\ge1$. We use
the invariant part of $A_N$ for each $y_i$ and its character-$j$ part for $T$.

\begin{lem}\label{ff:node-ring}
The algebra $A_n$ is free of rank $rn(a+b)$ over $R$, and each character submodule is free of
rank $n(a+b)$. The conditions \eqref{ff:res} on these equivariant residues define a scheme
$\mathcal N$ of finite type over the $s$-line. The family \eqref{eq:binomial} gives a section
of $\mathcal N$ over $\Spec\C[[s]]$.
\end{lem}
\begin{proof}
An $R$-basis of $A_n$ is
\[
                       1,u,\ldots,u^{ran-1},v,\ldots,v^{rbn}.
\]
Use $uv=s^L$ and solve for $u^{ran}$ in $Q^n$. Multiplication of the relation by positive
powers of $u$ and $v$ reduces all remaining powers, since $q'_b$ is invertible. Over
$\operatorname{Frac}(R)$ substitute $v=s^L/u$. The polynomial $u^{rbn}Q^n$ has degree $rn(a+b)$
and nonzero constant term, giving independence over that field. The kernel of the spanning map
vanishes after extension to $\operatorname{Frac}(R)$. As a submodule of a free module over the
domain $R$, it is torsion free and hence zero. Counting weights gives the character ranks.

Multiplication by $Q$ gives a split exact sequence of $R$-modules
\[
          0\longrightarrow A_{N-1}\xrightarrow{\,Q\,}A_N
                   \longrightarrow A_1\longrightarrow0
\]
since $Q$ is a non-zero-divisor in $A$ and $A_1$ is free. On the vector bundle of the specified
entries impose $\Delta(y)=0$ in $A_1$ and $P(y,T)=0$ in $A_N$. The exact sequence defines
$\Delta(y)/Q$ in $A_{N-1}$ over this closed locus. Invert the determinant of multiplication by
its reduction in $A_1$. This gives $\mathcal N$.

To construct the section, first take the quotient of the invariant complete ring
\[
                       \C[[s,U,V']]/(UV'-s^{rL})
\]
by the value of $\Delta$ on \eqref{eq:binomial}. This quotient is free of rank $a+b$ over
$\C[[s]]$. Indeed the reduction of $\Delta$ modulo $s$ has orders $a,b$ on the two branches and
is a non-zero-divisor. The special quotient has basis $1,U,\ldots,U^{a-1},V',\ldots,(V')^b$, by
the single relation between the two leading powers and its multiples. The $s$-adic topology
agrees with the maximal ideal topology on the quotient, since the maximal ideal modulo $s$ is
nilpotent. Lifting the basis successively modulo powers of $s$ proves finiteness. If
$sf=\Delta g$, reduction modulo $s$ forces $g\in(s)$, hence $f\in(\Delta)$. This proves torsion
freeness.

Expressing $U^a$ in the lifted basis gives a polynomial \eqref{eq:Qnode} in the ideal of
$\Delta$ with $q'_b$ a unit. Its special orders on the branches show that it differs from
$\Delta$ by a unit. Apply the same argument in the full completed node ring to $Q^N$. The
algebra $A_N$ after base change to this trait maps isomorphically onto $\mathcal A/(Q^N)$,
since the same basis works on both sides. Reducing the coordinates of \eqref{eq:binomial} after
projection to $Y$ gives the section.
\end{proof}

Denote the section's special point by $q_*$ and the special fibre of $\mathcal N$ by
$\mathcal N_0$. We can use the reduced spaces for all dimension estimates.

\begin{lem}\label{lem:generic-node}
We have
\begin{equation}\label{ff:node-lower}
 \dim_{q_*}\mathcal N_0\ \ge\ D_*,
 \qquad D_*=dN(a+b)+(p_++p_--J_+-J_-)/r .
\end{equation}
\end{lem}
\begin{proof}
Over the geometric generic field choose one $u_i$ from each orbit of roots with multiplicity
$l_i$. Then $\sum_i l_i=a+b$. Both $u_i$ and $v_i=s^L/u_i$ have positive valuation in the
parameter of the trait since their powers vanish in the special finite quotient. Hence the
substitutions $u=u_i(1+z)$, $v=v_i/(1+z)$ in the formal family converge coefficientwise over a
finite extension of $\C((s))$. After extending coefficients we may also take the indicated
roots in \eqref{eq:binomial}. The corresponding disks satisfy Proposition~\ref{ff:rawdisk}.

As in Lemma~\ref{ff:collision} we compare the product of the ordinary unmarked spaces at these
representatives with the generic fibre of $\mathcal N$. Change the variable in each factor by
$u=u_i(1+z)$ and make its polynomial $F_i(u)$ monic. On the open where the constant terms are
nonzero and all translates are pairwise coprime, form the product
\[
             \prod_i\prod_{g=0}^{r-1}\zeta^{gl_i}F_i(\zeta^{-g}u).
\]
It is invariant and monic, hence uniquely $U^b Q$ with $Q$ as in \eqref{eq:Qnode}, since
$V'=s^{rL}/U$. On each translate compose the residues with $\zeta^{-g}u$ and multiply the
primitive entry by $\zeta^{gj}$. Interpolation modulo the $N$-th powers gives equivariant
residues. The other factors and powers of $U$ are units at each root. Thus \eqref{ff:res} holds
and the morphism into the generic fibre is quasi-finite by the finiteness of the choices of
factors. It takes the given disks to the generic point of the section.

The orders of $P_T$ over all generic roots sum to $p_++p_-$, and those of $\rho$ sum to
$J_++J_-$. For either function the quotient of the completed node ring by the function is
finite free over the trait by the argument of Lemma~\ref{ff:node-ring}, since it divides
$\Delta$ and is nonzero on both special branches. A unit contributes zero. In general the
special length is the sum of the branch orders. Indeed the normalization of the special node
has cokernel one copy of the residue field, and the kernel and cokernel of multiplication by
the function on this field have the same dimension. On the generic fibre the local lengths are
the orders at the roots of $\Delta$. Each orbit contributes $r$ times the order of one
representative since both functions are eigenfunctions.

The product of components of largest dimension through the indicated disks has dimension at
least the sum of the bounds \eqref{ff:unmarked-est} over the representatives. By the preceding
order calculation this sum is $D_*$. Quasi-finiteness and specialization along the section, as
in Lemma~\ref{ff:collision}, give \eqref{ff:node-lower}.
\end{proof}

\subsection{The marked point on each branch}

On $\mathcal N_0$ near $q_*$ take polynomial representatives in the basis of
Lemma~\ref{ff:node-ring}. In the node ring we have $P(y,T)\in(Q^N)$ and $\Delta(y)=QC$ with
$C(0,0)$ a unit at $q_*$. As $j\ne0$, we have $T(0,0)=0$, and hence $P_T(y(0,0),0)=0$ by the
form of $P$. Evaluating \eqref{eq:primitive} at the node gives
\[
                   Q(0,0)C(0,0)\in\bigl(Q(0,0)^N\bigr).
\]
Since $Q(0,0)$ vanishes at $q_*$, the difference of $C(0,0)$ and any multiple of $Q(0,0)^{N-1}$
is a unit there. Thus $Q(0,0)=0$ on a neighbourhood of $q_*$ in $\mathcal N_0$.

Restriction to the branches gives monic polynomials $Q(u,0)$ and $Q(0,v)/q'_b$ of degrees
$ra,rb$. Together with the restricted residues they define maps to the spaces of
Section~\ref{ff:disks}, with a root marked at zero on each branch. Lemma~\ref{lem:recover}
gives the respective totals $p_\pm,J_\pm$ on the two branches, even when additional roots split
off. Evaluation at each marked root is regular and gives $y_0$ at $q_*$. Choose invariant lifts
of the projected series. Uniqueness in Hensel's lemma gives equivariant exact disks, and the
lifts to $W$ are equivariant by properness and uniqueness. Their centres on $Y$ are fixed
points in $S^\circ$ after shrinking around $q_*$. The two projected centres agree. Finiteness
of $\pi$ leaves only finitely many lifts of a given projected centre.

On the first branch use $h$ and on the second use $h^{-1}$, so that the parameter on either
branch has weight one. Denote it by $t$. Write $j_0=j$ or $r-j$ respectively. Let $l$ be the
marked order of $\Delta$, let $m=Nl$, and write $p,J$ for the corresponding orders of
$P_T,\rho$. Both $l$ and $m$ are multiples of $r$.

In eigenparameters on $W$ at the lifted centre, write $t_i\in\{0,\ldots,r-1\}$ for the weights.
For an equation of a component $G_i$ of the reduced inverse image of $\Delta=0$ through this
centre put
\[
              \nu_i=\ord_t G_i>0,\qquad A_i=A_Y(G_i).
\]
For a complementary parameter put $\nu_i=t_i$ and $A_i=1$. Here $\nu_i$ for a complementary
parameter records only the order forced by equivariance. In both cases
$\nu_i\equiv t_i\bmod r$. Set $c_\pm=\sum_i\nu_iA_i/r$ for the respective branches.

\begin{lem}\label{lem:branch}
Fix the projected centre in $\pi(S^\circ)$ and the data just specified on one branch. The
dimension of the space of possible marked residues is at most
\begin{equation}\label{eq:onebranch}
                    \frac{dm+p-J}{r}-c_\pm-k+\frac{j_0}{r}.
\end{equation}
Each orbit of nonzero roots of multiplicity $l'$ contributes at most $dNl'+p'-J'$, including
its position, where $p',J'$ are the orders at one representative.
\end{lem}
\begin{proof}
Each eigenparameter allows $m/r$ coefficients of its character modulo $t^m$. Prescribing the
orders along the $G_i$ removes $\sum_i\lfloor\nu_i/r\rfloor$ coefficients. The remaining
constants parametrize the corresponding stratum of the fixed locus on $W$. By the choice of
$S^\circ$, fixing the projected centre imposes $k$ further conditions there. Thus the dimension
upstairs is
\[
                       dm/r-\sum_i\lfloor\nu_i/r\rfloor-k .
\]
These computations take place in equivariant \'etale coordinates on smooth locally closed
spaces of jets.

The Jacobian of $W\to\A^d$ has order $e=J+\sum_i\nu_i(A_i-1)$. On equivariant tangent vectors
the variations are $t^{t_i}\delta_i(t^r)$, where $\delta_i$ is taken modulo $(t^r)^{m/r}$.
Multiplying column $i$ of the Jacobian matrix by $t^{t_i}$ gives a matrix over the invariant
series ring with determinant of order $(e+\sum_i t_i)/r$ in the parameter $t^r$. Each
elementary divisor order is at most this number. Since $e\le C_0l$, condition \eqref{eq:N}
gives
\[
                        m-e-\sum_i t_i>l .
\]
It follows by Smith normal form that the kernel has dimension $(e+\sum_i t_i)/r$ and preserves
all the prescribed contacts and centres. As in Lemma~\ref{lem:fixed-size}, generic rank bounds
the dimension of the projected $y$-jets by
\[
 \frac{dm}{r}-\sum_i\left\lfloor\frac{\nu_i}{r}\right\rfloor-k
       -\frac{e+\sum_i t_i}{r}
              =\frac{dm-J}{r}-\frac{\sum_i\nu_iA_i}{r}-k .
\]

For fixed projected jets the primitive entries lie in finitely many affine spaces as in
Section~\ref{ff:disks}. The derivative $P_T$ has character $-j_0$, so $p\equiv-j_0\bmod r$ and
$p>0$. Among the indices $m-p,\ldots,m-1$ the first has character $j_0$ and exactly $(p+j_0)/r$
have that character. Adding this dimension gives \eqref{eq:onebranch}. At a nonzero root, use
Lemma~\ref{lem:fixed-size} for one representative. The variety $Y$ is canonical since its log
discrepancies are positive integers. Equivariance determines the other $r-1$ residues.
\end{proof}

Only finitely many sets of contact data enter the dimension estimate. Indeed the degrees of the
branch polynomials bound the root multiplicities and all orders along components of the
discriminant. We can label the roots and choose orbit representatives by a finite choice for
each multiplicity type. The fixed strata have finite covers by coordinate opens as above.
Prescribed orders define locally closed sets of jets, and taking their images gives
constructible sets. Thus we may bound the dimension on each such set separately.

\subsection{Matching the two residues}

\begin{lem}\label{lem:match}
For some pair of the preceding choices of contact data, we have
\[
                   \dim_{q_*}\mathcal N_0\le D_*+d-k-c_+-c_- .
\]
\end{lem}
\begin{proof}
The two monic branch polynomials determine $Q$ up to the scalar $q'_b$. The leading
coefficients of $\Delta(y)$ at the two marked roots are the leading coefficients of $Q$ there
times the same nonzero constant $C(0,0)$. They are determined by the branch jets and therefore
determine $q'_b$.

Write $Q=Q_U+Q_V$ with $Q_U=Q(u,0)$ and $Q_V=Q(0,v)$, both with zero constant term. The
restriction from the nodal algebra modulo $Q^N$ to the two branch algebras has image the pairs
with equal constants. Indeed one can add representatives and subtract the common constant. The
kernel is a line of trivial character spanned by
\[
                              Q_U^N=-Q_V^N.
\]
The relation follows from $uv=0$. The class is killed by $u,v$ and is nonzero by the basis of
Lemma~\ref{ff:node-ring}. The two branch algebras have total dimension $rN(a+b)$ and equality
of constants is a single condition, so this class spans the kernel. There are therefore $d$
additional scalar choices for $y$ and none for $T$.

There is one further equation. Let $m_+,m_-$ be the respective orders of $Q^N$ at the marked
roots. Divisibility of $P(y,T)$ by $Q^N$ in the node ring implies
\begin{equation}\label{eq:match}
 \frac{[u^{m_+}]P(y(u,0),T(u,0))}{[u^{m_+}]Q_U^N}
    =\frac{[v^{m_-}]P(y(0,v),T(0,v))}{[v^{m_-}]Q_V^N}.
\end{equation}
Both quotients compute the constant term of the same element of the node ring. Fix the global
$y$-residue, including its $d$ extra coefficients, and choose its representative. Let $p$ be
the marked order of $P_T$ on the first branch. Vary just the coefficient of $T$ at $m_+-p$ on
that branch. The monomial $u^{m_+-p}$ has character $j$ and is free in the affine spaces used
in Lemma~\ref{lem:branch}. Chinese remainders allow the variation independently of the other
roots. The variation has zero constant term and hence lifts to the character-$j$ part of the
node ring.

Modulo $u^{m_++1}$ the change in the numerator on the left is obtained from
\[
                    \lambda u^{m_+-p} P_T(y,T),
\]
since $2(m_+-p)>m_+$. The coefficient of $u^{m_+}$ in this expression is $\lambda [u^p]P_T$,
with $[u^p]P_T\ne0$. Terms of order at least $m_+$ in a lift of the first primitive entry
cannot affect this computation, since $p>0$. The same observation on the second branch shows
that the right side is unchanged. Thus \eqref{eq:match} removes one dimension even in the full
affine spaces of primitive coefficients used for the upper bound.

On each branch the marked orders and $r$ times the orders at the nonzero orbit representatives
sum to the branch totals. In Lemma~\ref{lem:branch} the common projected centre was fixed
twice, and varying it adds at most $k$ dimensions. Adding the branch estimates gives
\[
 \begin{aligned}
   \dim_{q_*}\mathcal N_0
    &\le D_*-c_+-c_- -2k+\frac jr+\frac{r-j}r+k+d-1\\
    &=D_*+d-k-c_+-c_-
 \end{aligned}
\]
for a choice of data giving the largest bound. In particular the two fractional contributions
cancel the one equation at the node.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:opposite}]
Comparing Lemmas~\ref{lem:generic-node} and~\ref{lem:match} gives $c_++c_-\le d-k$. For either
of the chosen branches consider the corresponding stratum of the fixed locus on $W$. Its normal
parameters are precisely the equations of the incident components together with the
complementary parameters of nonzero character. Give them the positive integral weights $\nu_i$
at the generic point of the stratum. Denote the resulting monomial valuation by $w_\pm$.
Dividing the positive weights by their greatest common divisor gives the primitive weight
vector, hence the divisorial valuation of the corresponding weighted blow-up. Thus $w_\pm$ is a
positive integral multiple of a normalized divisorial valuation. The stratum dominates $S$ by
the choice of $S^\circ$. The monomial discrepancy formula gives
$A_Y(w_\pm)=\sum_i\nu_i A_i=rc_\pm$.

The residue field of the stratum is fixed. In the associated graded ring the initial form of
each normal parameter has character given by its weight modulo $r$ for the relevant branch
action. Thus every homogeneous element of degree $b$ has character $\zeta^b$ for that action.
Passing to fractions gives the asserted congruences on eigenfunctions for $h$ and $h^{-1}$.
Finally the determinant calculation gives $e+\sum_i\nu_i\equiv0\bmod r$. As $\rho$ has
character $-\kappa$ for $h$, the two orders satisfy $J\equiv\mp\kappa\bmod r$. Consequently
\[
          A_Y(w_\pm)= e+\sum_i\nu_i-J\equiv\pm\kappa\pmod r .\qedhere
\]
\end{proof}

\subsection{Proof of the termination theorem}

\begin{proof}[Proof of Theorem~\ref{ff:main}]
In dimension at most two there is no nontrivial small birational contraction. Suppose the
assertion holds in dimensions less than $d$, with $3\le d\le5$. An infinite sequence in
dimension $d$ gives, by Proposition~\ref{prop:lift}, an infinite sequence of elementary flips
of a $\Q$-factorial klt pair with complete flipping and flipped loci. By
Proposition~\ref{prop:indices}, applied using Theorem~\ref{th:opposite}, the set
\eqref{eq:finite-intro} is finite on this sequence for each $R>0$. Proposition~\ref{th:spec}
gives \eqref{ff:lsc} on every model. Proposition~\ref{prop:stop} now contradicts infinitude of
the lifted sequence. Since each original flip gives a nonempty finite program, this proves the
assertion for the original pair.
\end{proof}

\appendix
\section{The dimension estimate for unmarked disks}\label{ff:unmarked}

We prove Proposition~\ref{ff:rawdisk}. In the curve calculation of Section~\ref{ff:spec} the
variety downstairs was terminal and $\Q$-factorial. For Theorem~\ref{th:opposite} we need the
estimate on a Gorenstein klt variety with a cyclic action. We use the same argument in the two
cases. The auxiliary minimal model program over $X$ can end with a small morphism to $X$. Over
the smooth locus of $X$ this morphism is an isomorphism, which suffices for the dimension
comparison.

\subsection{The auxiliary models}

Let $E$ be an effective Cartier divisor on a scheme or a Deligne--Mumford stack $T$, with
canonical section $s_E$ of $\cO_T(E)$. Over a morphism $a\colon T'\to T$ an object of the root
stack of order $M$ is a line bundle $L$ with a section $s$ on $T'$ and an isomorphism
$(L^{\otimes M},s^M)\simeq a^*(\cO_T(E),s_E)$. The separate root stack of several divisors is
the fibre product of their root stacks. Locally, for $E_i=(x_i=0)$, its chart is given by
$z_i^{M_i}=x_i$ with the action of $\prod_i\mu_{M_i}$. A disk generically off these divisors
lifts if and only if each order along $E_i$ is divisible by $M_i$. Indeed the units of $k[[z]]$
have roots of every positive order.

We use the following geometric construction, proved in Appendix~\ref{ff:curves}. The morphisms
to $X$ in the statement are fixed throughout the deformations of disks.

\begin{prop}\label{prop:auxiliary}
Let $X$ be an affine $\Q$-Gorenstein klt variety, and $\mu\colon V\to X$ a projective
resolution with simple normal crossings exceptional divisor $\sum E_i$. There is a finite
$(K_V+\sum E_i)$-MMP over $X$
\[
                      V=Y_0\dashrightarrow\cdots\dashrightarrow Y_m
\]
ending with a small morphism $Y_m\to X$. There are positive integers $M_i$ and smooth separated
Deligne--Mumford stacks $\cS_j$ of finite type with coarse spaces open in $Y_j$, with the
following properties.
\begin{enumerate}
\item $\cS_0$ is the separate root stack of the $E_i$ of orders $M_i$. Over $X_{\reg}$ the map
$\cS_m\to X$ is an isomorphism. The inverse image on $\cS_m$ of any closed subset of $X$ of
codimension at least two has codimension at least two.
\item On the corresponding isomorphism opens of a step the two stacks agree. In a flip the
inverse image of the flipping locus in $\cS_j$ has codimension at least two.
\item At a divisorial contraction of $E$ the reduced inverse image $\cE$ of $E$ in $\cS_j$ is a
smooth Cartier divisor. Through every geometric point of a dense open of $\cE$ passes a map
$h\colon\PP^1\to\cE$, contracted on the coarse space by the step, with
\[
           h^*N_{\cE/\cS_j}\simeq\cO_{\PP^1}(-1),
                    \qquad H^1(\PP^1,h^*T_{\cE})=0 .
\]
\end{enumerate}
These assertions on the stacks and curves hold after extension to any algebraically closed
coefficient field.
\end{prop}

\subsection{Two deformations of a disk}

The first deformation avoids a prescribed subset of codimension at least two. At a divisorial
contraction a transverse disk may still meet the exceptional divisor. The second deformation
uses the curve of normal degree $-1$ to move the disk away from that divisor. We give both
arguments following \cite[Lemmas~6.2--6.3]{LiuS}.

\begin{lem}\label{lem:translation}
Let $\cS$ be a smooth Deligne--Mumford stack of finite type over $k$, let $g$ be a regular
function on it and let $D=(g=0)_{\rm red}$. Suppose a disk $\gamma$ has finite positive
$g$-order. Given a closed subset of codimension at least two, there is a wedge with special
disk $\gamma$ such that at every geometric generic root of $g$ the corresponding disk meets $D$
transversely at a smooth point outside the given subset.
\end{lem}
\begin{proof}
Choose an affine \'etale scheme chart through the closed point of the disk. The disk lifts
through a chosen point of this chart by strict henselianity, using an \'etale scheme cover of
the base-changed algebraic space if necessary. In completed parameters write the disk as
$x=a(z)$ and the local equation of the reduced divisor as $G(x)$. Working on the component
containing the disk, with $w$ a tuple of $\dim\cS$ parameters, the hypersurface
\[
                         G(a(z)+w)=0
\]
in $\Spec k[[w,z]]$ is reduced by excellence and formal translation. It is finite flat over
$\Spec k[[w]]$ by Weierstrass preparation, and generically \'etale in characteristic zero.

The inverse image under translation of the given closed subset together with
$\operatorname{Sing}D$ has dimension at most $\dim\cS-1$. The image of its intersection with
the hypersurface under the finite projection, and the image of the non-\'etale locus, are
proper closed subsets. Choose a line $w=s\lambda$ whose generic point misses both. It suffices
to choose $\lambda$ where the first nonzero homogeneous part of a series vanishing on their
union is nonzero. Then $x=a(z)+s\lambda$ gives the desired wedge. Every root of the pullback of
$g$ is a root of the translated reduced equation, and the latter roots are simple on the
geometric generic fibre.
\end{proof}

\begin{lem}\label{lem:moveE}
Let $\cS$ be a smooth Deligne--Mumford stack with a morphism $g\colon\cS\to X$ to an affine
variety. Let $\gamma$ be a disk meeting a smooth Cartier divisor $\cE$ transversely. Suppose
that $h\colon\PP^1\to\cE$ satisfies the two bundle conditions of
Proposition~\ref{prop:auxiliary}\textup{(iii)}, with an identification $h(v_0)\simeq\gamma(0)$.
There is a wedge $\zeta\colon\Spec k[[s,z]]\to X$ with special disk $g\gamma$ such that, for
every $b>0$ integral and every $c\in r k[[r]]$, the disk
\[
             \zeta(r^b,c+u)\colon\Spec k((r))[[u]]\longrightarrow X
\]
lifts to $\cS\setminus\cE$.
\end{lem}
\begin{proof}
Blow up the maximal ideal $\mathfrak n$ of $R=k[[s,z]]$. Let $P$ be the exceptional line, $I$
its ideal and $H$ the strict transform of $s=0$. Identify $P$ with the source of $h$ so that
$P\cap H=v_0$. Put $P_m=V(I^m)$ for $m\ge1$.

We extend $h$ to compatible maps on $P_m$ agreeing with $\gamma\bmod z^m$ along $H$. Put
$T=h^*T_{\cS}$. The normal sequence gives $H^1(T)=0$. Given a map on $P_m$, its local lifts to
$P_{m+1}$ with specified reduction form a torsor under $T(m)$ since
$I^m/I^{m+1}\simeq\cO_P(m)$. This follows in smooth \'etale charts by taking differences of
lifts as derivations. Identifications lifting a fixed one are unique when they exist, since the
diagonal is unramified. The vanishing of $H^1(T(m))$ gives a global lift. The vanishing of
$H^1(T(m-1))$ allows us to prescribe the next coefficient at $v_0$, as the fibre of the ideal
quotient on $H$ is $(z^m)/(z^{m+1})$. Both vanishings follow by splitting $T$ on $\PP^1$.

The first-order conormal map
\[
                h^*N^\vee_{\cE/\cS}\longrightarrow I/I^2
\]
is a map of two copies of $\cO_P(1)$, nonzero at $v_0$ by transversality. It is therefore an
isomorphism. Nakayama's lemma gives $I/I^m$ as the pullback ideal of $\cE$ on $P_m$.

The restriction map $R/\mathfrak n^m\to H^0(P_m,\cO_{P_m})$ is an isomorphism. Indeed it
induces the usual identifications of $\mathfrak n^i/\mathfrak n^{i+1}$ with the degree-$i$
homogeneous polynomials on $P$ for $0\le i<m$, and $H^1(P,\cO_P(i))=0$ for these $i$. Since $X$
is affine, composition with $g$ defines a wedge $\zeta$ on $X$. The restriction to $H$ gives
the special disk. At each closed point of $P$ we also get a map from the spectrum of the
completed local ring of the blow-up to $\cS$. Indeed each local Artin thickening of order $m$
factors through $P_m$. Lift compatibly to a single affine \'etale chart by formal \'etaleness
and take the inverse limit there. On the completion the projection is the pullback of $\zeta$,
and the pullback ideal of $\cE$ is $I$.

For $s=r^b$ substitute $z=c+r^n t$ in $k[[r,t]]$ with $n>b$. The ideal $\mathfrak n$ becomes
$(r^{\min(b,\ord_r c)})$, where $\ord_r0=\infty$. Thus the substitution lifts to the blow-up
and factors through one of the completed local rings just considered. Now use the
coefficientwise homomorphism
\[
                k[[r,t]]\longrightarrow k((r))[[u]],\qquad
                t\longmapsto r^{-n}u .
\]
Since $r$ becomes a unit, the pullback of $I$ is the unit ideal. Its composite with
$k[[r,u]]\to k[[r,t]]$ given by $u\mapsto r^nt$ is the natural inclusion. Hence the projected
disk is exactly $\zeta(r^b,c+u)$, as claimed.
\end{proof}

\subsection{The lower bound}

\begin{proof}[Proof of Proposition~\ref{ff:rawdisk}]
Let $g_j\colon\cS_j\to X$ be the maps of Proposition~\ref{prop:auxiliary}. We prove
\eqref{ff:unmarked-est} for every disk which lifts to $\cS_j$, by descending induction on $j$,
simultaneously for all finite positive orders and all algebraically closed coefficient
extensions.

Write $X^\circ$ for the smooth locus of $X$ with the singular locus of the reduced inverse
image of $\Delta=0$ removed. Its complement has codimension at least two. First consider a disk
transverse to that reduced divisor at a point of $X^\circ$. The functions $\Delta,P_T,\rho$
there are units times powers of one parameter. In particular $\ell,p,J$ are fixed for nearby
transverse jets, and $J$ is the integral Jacobian order of $\pi$. Vary the jet modulo
$t^{N\ell}$ on $X^\circ$, the root position, and the last $p$ coefficients of the primitive
entry. This gives a parameter space of dimension
\[
                        dN\ell-1+1+p.
\]
On the full jet space of $X^\circ$ the differential of the projected jet map has kernel of
dimension $J$ by Smith normal form, since $J\le\ell<N\ell$. Its restriction to the transverse
jets has kernel of dimension at most $J$. Once the lifted jet is fixed the added primitive
coefficients are determined by the residue. The fibres thus have dimension at most $J$, giving
the desired lower bound.

For a disk lifting to $\cS_j$, apply Lemma~\ref{lem:translation} to $g_j^*\Delta$ and project
the wedge to $X$. By Lemma~\ref{ff:collision} it suffices to prove the lower bound for each of
the disks at the geometric generic roots. We specify the subset to be avoided according to the
step.
\begin{enumerate}
\item At $j=m$ avoid the inverse image of $X\setminus X^\circ$. It has codimension at least two
and the stack over $X^\circ$ is $X^\circ$ itself. The preceding calculation applies to all the
disks.
\item At a flip avoid the inverse image of the flipping locus. Each resulting disk is contained
in the open on which the stacks agree, since its closed point lies there. Thus it lifts to
$\cS_{j+1}$.
\item At a divisorial contraction, $\cE$ is a component of the reduced inverse image of
$\Delta=0$, since $E$ is the transform of an exceptional prime of $V\to X$. Avoid the
complement in $\cE$ of the open in Proposition~\ref{prop:auxiliary}\textup{(iii)}. This
complement has codimension at least two in $\cS_j$. A disk centred off $\cE$ already lifts to
$\cS_{j+1}$. A disk centred on $\cE$ meets it transversely. Over the algebraic closure of the
generic field apply Lemma~\ref{lem:moveE} to that disk. All disks at the geometric generic
roots of the second wedge lift off $\cE$, hence to $\cS_{j+1}$. Apply induction over the
algebraic closure of this second Laurent series field. Lemma~\ref{ff:collision} first for the
second wedges and then for the first gives the assertion.
\end{enumerate}
At $j=0$ the lifting condition is precisely the divisibility in the statement of
Proposition~\ref{ff:rawdisk}.
\end{proof}

\section{Vertical rational curves}\label{ff:curves}

We prove Proposition~\ref{prop:auxiliary}. Lemma~\ref{lem:moveE} requires a rational curve
along which the normal line of the exceptional divisor has degree $-1$. Suppose we have a
contracted curve on the stack along which that degree is $-e$. By taking a root of order $e$ we
can lift the curve so that the new normal line has degree $-1$. We must choose this order
compatibly with the subsequent contractions. For this we use the construction of Xu
\cite[Theorem~3.1 and Propositions~5.1--5.2]{Xu}. The induction is on the dimension of the
ambient pair. Its lower-dimensional input is applied to a general fibre of the exceptional
divisor over its image.

\subsection{Rational curves meeting a boundary in at most one point}

We recall the part of logarithmic bend-and-break that we need. We include the calculation with
the parameter line, following Chen and Tseng \cite[Theorem~1.1 and \S\S2--5]{CT}.

\begin{lem}\label{lem:line}
Let $V$ be smooth projective, $D=\sum_{i=1}^sD_i$ a reduced simple normal crossings divisor and
$f\colon C\to V$ the normalization of an integral curve meeting $V\setminus D$. Suppose
$\delta=-\deg f^*(K_V+D)>0$. For general $c\in C$ there is a nonconstant morphism
$g\colon\PP^1\to V$ with $g(0)=f(c)$ and $g^{-1}D$ supported at infinity.
\end{lem}
\begin{proof}
Embed $V$ in $\PP^b$ and put $A=f^*\cO_V(1)$, $a=\deg A$. On $C\times V$ consider the torsor of
isomorphisms $\cO_V(1)\simeq A$, suppressing the projections. It identifies with the nonzero
affine cone over $V$ in $\Tot_C(A^{\oplus(b+1)})$. Add isomorphisms
\[
               \cO_V(D_i)\simeq f^*\cO_V(D_i)
\]
carrying each canonical section to its pullback along $f$. Denote the resulting scheme by $W$.
Over the graph of $f$ the identity isomorphisms give a section $\sigma$ of $W\to C$. Near
$\sigma$ the equations have the form $u_i z_i=z_i\circ f$ for units $u_i$ and local equations
$z_i$ of $D_i$. In the relative differential use $dz_i$ for the divisors through the image
point and $du_i$ for the others. This proves smoothness along $\sigma$.

Let $G$ be the pullback by $\sigma$ of the tangent bundle relative to $C$ of the product of the
$s+1$ torsors over $C\times V$. Put $E=\sigma^*T_{W/C}$. The sequences
\[
 \begin{aligned}
 0&\longrightarrow\cO_C^{s+1}\longrightarrow G
                       \longrightarrow f^*T_V\longrightarrow0,\\
 0&\longrightarrow E\longrightarrow G
              \longrightarrow\bigoplus_i f^*\cO_V(D_i)\longrightarrow0
 \end{aligned}
\]
give $\operatorname{rk}E=r=\dim V+1$ and $\deg E=\delta$. Off $f^{-1}D$ the isomorphisms for
the $D_i$ are uniquely determined, also after infinitesimal base change.

Consider relative jets based at $\sigma$ modulo $t^{k+1}$. In centred \'etale coordinates there
are $r$ coefficients of each weight $q=1,\ldots,k$ for the action by rescaling $t$. A change of
coordinates acts on the weight-$q$ coefficients by the tangent transition plus a polynomial of
weight $q$ and ordinary degree at least two in lower coefficients. Let $P$ be the relative
weighted $\Proj$ of the algebra of polynomial functions on these jets. Write $H$ for the
rational hyperplane class and $F$ for a fibre. Put $m=rk=\dim P$, $v=(k!)^{-r}$ and
$h_k=\sum_{q=1}^k1/q$. We claim that
\begin{equation}\label{eq:jetdeg}
                        H^{m-1}F=v,\qquad H^m=-v\delta h_k.
\end{equation}
Indeed the filtration by order of vanishing at the zero jet on each weight piece has associated
graded given by the symmetric algebra on copies of $E^\vee$ in the indicated weights. The
generating functions for ranks and degrees respectively are
\[
      P_k(z)=\prod_{q=1}^k(1-z^q)^{-r},\qquad
                   -\delta P_k(z)\sum_{q=1}^k\frac{z^q}{1-z^q}.
\]
For the second formula, the slope of $\operatorname{Sym}^j E^\vee$ is $-j\delta/r$. Inserting
this factor in each weighted symmetric algebra gives the stated series. The leading poles at
one have orders $m,m+1$ and coefficients $v,-v\delta h_k$ in powers of $1-z$. All other poles
have smaller orders since the weight-one factor is regular there. For a sufficiently divisible
Veronese, relative Serre vanishing and Riemann--Roch on $C$ identify the two leading
coefficients with the intersection numbers in \eqref{eq:jetdeg}.

Now $(H+\delta h_kF/(2m))^m<0$. There is an integral curve of negative degree for this class,
and it dominates $C$ by relative ampleness. After a finite cover of its normalization choose a
rational nonzero affine representative of the weighted jet, by taking a closed point of the
cone over its generic point. If the coefficients are $x_{iq}$, the minimum
\[
                   \alpha_x=\min_{x_{iq}\ne0}\frac{\ord_x(x_{iq})}{q}
\]
is independent of the chart by weighted homogeneity in both directions. The minima vanish
except at finitely many points. After another finite cover they are integers. Indeed, if $D_0$
clears the denominators of the $\alpha_x$, we may use weak approximation to choose a rational
function with simple zeros at the specified points and adjoin a $D_0$-th root of that function.

On the resulting smooth curve $\pi\colon C'\to C$ set $L=\cO_{C'}(\sum_x\alpha_x x)$, using the
orders on $C'$. Divide each coefficient of weight $q$ by the $q$-th power of the local
expression of the rational section $1$ of $L$. The resulting coefficients are regular and at
each point some coefficient is a unit. When the frame of $L$ changes by $u$, the coefficients
change by $u^q$ and the fibre coordinate by $u^{-1}$. Thus we have a jet on the $k$-th
infinitesimal neighbourhood of the zero section of $\Tot(L)$. For $M$ sufficiently divisible,
evaluation of the weight-$M$ polynomials surjects onto $L^{-M}$, since every weight divides $M$
and some coordinate is a unit. This gives the original map to $P$ by equality at the generic
point. Hence $\cO_P(M)$ pulls back to $L^{-M}$ and
\begin{equation}\label{eq:positiveL}
                        \frac{\deg L}{\deg\pi}>\frac{\delta h_k}{2rk}.
\end{equation}

Let $b_0$ bound the degrees of homogeneous generators of the ideals of $V$ and of the $D_i$ in
$\PP^b$. Take $k$ large enough that $\delta h_k>2rb_0a$. The weight-$q$ coefficients of the
homogeneous coordinates are sections of $\pi^*A\otimes L^{-q}$. By \eqref{eq:positiveL} they
vanish for $q>a\deg\pi/\deg L$. The coordinates are therefore polynomials in the fibre
parameter of degree $<k/b_0$. Every substituted generator has degree $<k$. The equations of $V$
vanish modulo $t^{k+1}$, so they vanish identically. We have obtained a rational map
$\Tot(L)\dashrightarrow V$ regular along the zero section.

Near that section the pullback of $D_i$ is exactly the vertical divisor given by $(f\pi)^*D_i$
on $C'$. To check multiplicities, let $g_i$ be the pulled-back equation in the local ring of
$C'$ at a point. Use a projective coordinate which is a unit at $t=0$. The equation of the
isomorphism for $D_i$ shows that after clearing a power of this coordinate every substituted
homogeneous generator of $D_i$ vanishes modulo $(g_i,t^{k+1})$. The degree bound implies actual
divisibility by $g_i$ coefficient by coefficient. By Nakayama's lemma some homogeneous
generator cuts out $D_i$ locally on $V$. For this generator the quotient by $g_i$ is a unit
along $t=0$, by restriction and cancellation of the nonzero element $g_i$.

The map on the generic fibre is nonconstant. Otherwise every positive-order coefficient tuple
would be proportional to the constant tuple. The proportionality factors give global sections
of $L^{-q}$ since the constant tuple has no common zero. They all vanish by positivity of
$\deg L$, contrary to the nonzero jet where the divisor frames are uniquely determined.

Compactify to the bundle of lines in $\cO_{C'}\oplus L$. The zero section is linearly
equivalent to the infinity section plus the pullback of $L$. Every horizontal irreducible curve
other than the infinity section has nonnegative intersection with infinity and positive
intersection with the pullback of $L$. Thus only the infinity section can be disjoint from
zero. Resolve the rational map by point blow-ups off the zero section. All exceptional curves
are vertical. By the pullback calculation, a horizontal component of the inverse image of $D$
is disjoint from zero, so its image on the ruled surface is the infinity section. Exclude the
finitely many fibres containing blow-up centres or vertical boundary components. The resulting
ruling fibres have positive degree in $\PP^b$ and meet the boundary only at infinity. The
intersections of these fibres with the zero section map onto a dense open of the given curve.
\end{proof}

\subsection{Free maps to root stacks}

Let $\mathcal V$ be the separate root stack of orders $n_i$ along a simple normal crossings
divisor $\sum_i A_i$ on a smooth variety $V$. Write $p\colon\mathcal V\to V$ for the coarse
map, $R_i$ for the reduced inverse image of $A_i$ and $D=\sum_{i\in I}R_i$ for a subsum. The
local charts in Appendix~\ref{ff:unmarked} give
\begin{equation}\label{eq:rootK}
 K_{\mathcal V}+D
      =p^*\left(K_V+\sum_{i\in I}A_i+
                        \sum_{i\notin I}(1-1/n_i)A_i\right).
\end{equation}
For any smooth separated Deligne--Mumford stack $\mathcal V$ with a reduced simple normal
crossings divisor $D$, call an ordinary morphism $f\colon\PP^1\to\mathcal V$
\emph{logarithmically free} if its coarse map is nonconstant, its image is not contained in
$D$, and $f^*T_{\mathcal V}(-\log D)$ is globally generated. The source here is the scheme
$\PP^1$.

\begin{lem}\label{lem:free}
In \eqref{eq:rootK} suppose $V$ is projective. If through a general point of $V$ there passes
the coarse image of a map $b\colon C\to\mathcal V$ from a smooth projective curve with
$\deg b^*(K_{\mathcal V}+D)<0$, then there is a logarithmically free map
$\PP^1\to(\mathcal V,D)$.
\end{lem}
\begin{proof}
We use the frame construction of \cite[\S3.2, Lemma~3.1 and the proof of Proposition~3.2,
equations~(3.3)--(3.4)]{CT2} and \cite[Proposition~2.10 and Lemma~3.2]{Xu}.
Put $M_i=b^*\cO(R_i)$ and choose a line bundle $J$ on $C$ such that $J$ and all
$J\otimes M_i$ are very ample. Realize each as the pullback of $\cO(1)$ by a base point free
pencil. Base change the resulting map to a product of projective lines by the product of
elliptic double covers and normalize a component dominating $C$. This gives a finite cover
$\pi\colon C'\to C$ and a map $a\colon C'\to A$ to a product of elliptic curves. Let $H_0,H_i$
denote the pullbacks to $A$ of $\cO(1)$ from the factors for $J,J\otimes M_i$, respectively.
Then $L_i=H_i\otimes H_0^{-1}$ satisfies $\pi^*M_i\simeq a^*L_i$.

On $A\times\mathcal V$ take the torsor of simultaneous isomorphisms $L_i\simeq\cO(R_i)$. It is
a smooth quasi-projective scheme. In fact each framed root is a section of $L_i$ and an
isomorphism $L_i^{n_i}\simeq\cO_V(A_i)$ taking its $n_i$-th power to the prescribed section.
These are locally closed conditions in bundles over $A\times V$ and the frames remove all
automorphisms. The map $(a,b\pi)$ lifts to the torsor.

Take a smooth projective compactification with reduced simple normal crossings boundary
consisting of the complement and the closure of the inverse image of $D$, by resolving away
from the original simple normal crossings open. The lifted complete curve has negative
logarithmic canonical degree since the torus directions and the canonical bundle of $A$ are
trivial. Apply Lemma~\ref{lem:line} to the normalization of its image. Through a general point
of this curve we get a nonconstant map from $\A^1$ to the torsor off the boundary. Its
projection to $A$ is constant. If the projection to $V$ were constant as well, the map would
lie in a torus over a point off all $A_i$, which is impossible. Extend the projection to $V$
over infinity. Precomposition by $t\mapsto t^N$ with all $n_i\mid N$ gives divisible orders
also at infinity, so we can lift to $\mathcal V$ by taking the divided contact divisors on
$\PP^1$. The lift meets $D$ only possibly at infinity.

The resulting maps belong to countably many families of finite type. Indeed fix the degree of
the coarse map and stratify the ordinary Hom scheme by the degrees $d_i$ of the pulled-back
divisor lines. On a connected stratum $T$, each such line on $\PP^1\times T$ is the tensor
product of $\cO(d_i)$ with a line from $T$. Trivialize the latter on a finite open cover. For
$n_i\mid d_i$ impose on sections of $\cO(d_i/n_i)$ the polynomial conditions that their powers
equal the prescribed sections. These equations describe every geometric lift up to isomorphism,
since the power isomorphisms differ by scalars which have roots. The universal sections give
families of maps to the stack. Requiring zero to miss all the roots and the affine line to miss
$D$ gives constructible conditions. Stratify further by smooth integral parameter schemes.

One family evaluates dominantly at zero. Otherwise choose a test curve through a point outside
the countably many proper closures of the evaluation images. Each such closure meets the curve
in finitely many points, whereas we obtained maps through general points of the curve. In a
dominant family the pullbacks of the components of $D$ are supported on $\{\infty\}\times T$.
Their local equations are units times fixed powers of a parameter at infinity. Differentiation
in directions on $T$ therefore gives sections of the pulled-back logarithmic tangent bundle. By
generic smoothness of evaluation at zero, these generate the fibre there for a general member.
Splitting on $\PP^1$ gives global generation.
\end{proof}

\begin{lem}\label{lem:deform}
Let $\cS$ be a smooth separated Deligne--Mumford stack of finite type with quasi-projective
coarse space and a reduced simple normal crossings divisor $\cD$. The general deformation of a
logarithmically free map to $(\cS,\cD)$ is logarithmically free, avoids any prescribed closed
subset of codimension at least two, and has distinct transverse contacts with $\cD$.
\end{lem}
\begin{proof}
We recall the deformation argument also for use with a nodal source. For a proper flat finitely
presented family of nodal curves the relative Hom-stack is algebraic and locally of finite
presentation by \cite[Theorem~1.2]{HR}. The target has finite stabilizers and is
quasi-separated. For a map $u$ from a fibre, the obstruction to lifting across a small Artin
extension lies in $H^1(u^*T_{\cS})$ tensored with its kernel. Indeed smooth \'etale charts give
local lifts, their differences are derivations and identifications reducing to a specified one
are unique by unramifiedness of the diagonal. With prescribed evaluation at a smooth section
$z$ one uses $u^*T_{\cS}(-z)$. Vanishing gives smoothness, hence an extension after \'etale
localization using a smooth presentation.

For a logarithmically free map $f$, the bundle $f^*T_{\cS}$ is generated at any point off
$\cD$, hence globally by splitting. In particular $H^1(f^*T_{\cS}(-z))=0$ for every $z$. The
universal evaluation on a smooth parameter chart is smooth along the entire curve and remains
so after shrinking by properness. The degree of the coarse map against an ample line bundle is
locally constant. Logarithmic freeness is open by semicontinuity applied to the pulled-back
logarithmic tangent bundle twisted by $-z$. The dimension of the inverse image of a prescribed
subset of codimension at least two shows that the general curve avoids it. Include the pairwise
intersections of components of $\cD$ in this subset. The inverse image of the remaining smooth
divisor is smooth and, after shrinking, finite over the parameter space. It is generically
\'etale in characteristic zero.
\end{proof}

\subsection{The auxiliary minimal model program}\label{ff:vertical}

The following assertion will be applied to the general fibres of the exceptional divisors in
Proposition~\ref{prop:auxiliary}.

\begin{prop}[{\cite[Theorem~3.1]{Xu}}]\label{prop:freeprojective}
Let $(X,\Gamma)$ be a projective dlt pair of dimension $n\ge1$ with coefficients $1$ or $1-1/r$
for integers $r\ge2$. Suppose that $\lfloor\Gamma\rfloor$ is $\Q$-Cartier and $-(K_X+\Gamma)$
is nef and big. On the smooth simple normal crossings locus take the separate root stack of
order $r$ along the components of coefficient $1-1/r$, with arbitrary positive orders along the
components of $\lfloor\Gamma\rfloor$. There exists a logarithmically free morphism from $\PP^1$
to this stack for the reduced inverse image of $\lfloor\Gamma\rfloor$.
\end{prop}

We consider together the projective pair of Proposition~\ref{prop:freeprojective} and the
affine variety of Proposition~\ref{prop:auxiliary}, taking $\Gamma=0$ in the affine case. In
the projective case take a projective log resolution $\mu\colon Y_0\to X$ whose exceptional
divisors have positive log discrepancies, as in the definition of dlt. In the affine case take
the given resolution. Let $\Gamma_0$ be the strict transform of $\Gamma$ plus the reduced
exceptional divisor. Then
\begin{equation}\label{eq:veryexc}
 K_{Y_0}+\Gamma_0=\mu^*(K_X+\Gamma)
                       +\sum_{E\ {\rm exceptional}} A_{X,\Gamma}(E)E.
\end{equation}
The sum is effective with every indicated coefficient positive. It is very exceptional over $X$
since the strict transform of each prime on $X$ lies outside its support. Applying
\cite[Corollary~1.2 and Theorem~3.4]{Bir} to \eqref{eq:veryexc} gives a finite
$(K_{Y_0}+\Gamma_0)$-MMP over $X$ with scaling of an ample divisor,
\[
                Y_0\dashrightarrow Y_1\dashrightarrow\cdots\dashrightarrow Y_m,
\]
on whose last model the transform of the exceptional sum vanishes. All intermediate pairs are
$\Q$-factorial dlt. The program contracts all the exceptional primes of $\mu$ and extracts
none. Thus $Y_m\to X$ is small and the adjoint of the final pair is the pullback of
$K_X+\Gamma$. It is an isomorphism over $X_{\reg}$, by the argument with a relatively ample
divisor in Lemma~\ref{ff:compat}. The inverse image of a subset of codimension at least two
still has codimension at least two.

\begin{lem}\label{ff:charts}
On each intermediate model one can first take the simultaneous index stack for the canonical
divisor and all the boundary primes, and then take separate roots along the inverse images of
the boundary primes. Use order $r$ at coefficient $1-1/r$, and arbitrary positive orders on the
integral part. The resulting stack has finite normal Gorenstein klt charts over the model, on
which the reduced inverse images of the boundary primes are Cartier. For equal orders on
corresponding divisors the stacks agree on the common isomorphism opens of successive steps.
\end{lem}
\begin{proof}
Write $Y$ for the model and $P_i$ for its boundary primes. For $P=K_Y,P_1,\ldots,P_s$ form the
grading quotients
\[
                   \left[\Spec_Y\bigoplus_{a\in\Z}\cO_Y(aP)
                                      \bigm/ \Gm\right].
\]
Normalize the component of their fibre product over $Y$ dominating $Y$. Locally trivialize
Cartier multiples of the divisors. Setting the invertible homogeneous generators in those
degrees equal to one realizes the stack as a finite group quotient. The chart $p\colon W\to Y$
is the normalization in the product of the corresponding cyclic torsors on the common Cartier
locus. It is finite and is \'etale over this locus, whose complement has codimension at least
two.

The variety $Y$ is klt since the pair is $\Q$-factorial dlt. Each component of $W$ is klt by
finite crepant pullback. The tautological line bundles of the grading quotients agree with the
corresponding divisor bundles in codimension one and hence with their reflexive extensions by
normality. In particular the line for $K_Y$ is $\omega_W$. As $W$ is Cohen--Macaulay, it is
Gorenstein. Each $p^*P_i$ is Cartier and generically reduced, hence reduced by
Cohen--Macaulayness.

Choose semi-invariant equations $a_i$ of $p^*P_i$ in these local trivializations. To take roots
of orders $n_i$, use the equations $t_i^{n_i}=a_i$. For each element $g$ of the index group
take all lifts acting on $t_i$ by $\lambda_i$ with $\lambda_i^{n_i}=\chi_i(g)$, where $\chi_i$
is the character of $a_i$. Taking invariants first under the groups of roots of unity and then
under the index group gives the coarse space $Y$. The monic equations form a regular sequence
and define a finite free Gorenstein algebra over $W$. At a point of codimension one the
construction uses only \'etale extensions and at most one root of a parameter, so Serre's
criterion gives normality. Write $q\colon Z\to W$ for the map adjoining the roots and
$\tau=pq\colon Z\to Y$ for the composite. Then
\[
 K_Z=q^*\Bigl(K_W+\sum_i(1-1/n_i)p^*P_i\Bigr)
              =\tau^*\Bigl(K_Y+\sum_i(1-1/n_i)P_i\Bigr).
\]
The fractional coefficients of the original boundary are unchanged and each coefficient one has
decreased. Thus the pair on the right is klt and so is $Z$ by the finite discrepancy formula.
The parameter $t_i$ cuts out the reduced inverse image of $P_i$, since this Cartier divisor is
generically reduced in a Cohen--Macaulay scheme.

These constructions commute with restriction to open subsets. On the isomorphism open of a
step, the divisorial sheaves and the sections defining corresponding boundary divisors agree. A
divisor contracted by the step contributes a trivial factor away from its support. This proves
the compatibility.
\end{proof}

On each stack take the smooth open where the reduced inverse image of the integral part has
simple normal crossings. Denote it by $\cS_j$. These are separated Deligne--Mumford stacks of
finite type by the finite quotient charts. The same charts show that inverse images of subsets
of codimension at least two have codimension at least two. The first stack is the full separate
root stack on $Y_0$. In the affine case the last stack restricts to $X_{\reg}$ over that locus,
since every exceptional prime has disappeared and the canonical divisor is Cartier there. This
gives parts \textup{(i)} and \textup{(ii)} of Proposition~\ref{prop:auxiliary}.

\subsection{The normal degree on a contracted curve}

Assume Proposition~\ref{prop:freeprojective} in dimensions less than $n=\dim Y_0$. We choose
the root orders of the exceptional divisors in reverse order of contraction. At a divisorial
step write the boundary on its source $Y$ as $\Delta+E+D$, where $E$ is contracted, $\Delta$ is
fractional and $D=\sum_i D_i$ is the rest of the integral part. The orders $n_i$ along the
$D_i$ have already been chosen. Denote by $\cE$ and $\cD$ the reduced inverse images of $E$ and
$D$ on the smooth stack open $\cS$.

\begin{lem}\label{lem:vertical}
We can choose the root order of $E$ so that through any geometric point of a dense open of
$\cE$ there passes an ordinary map $h\colon\PP^1\to\cE$, contracted on the coarse space by the
step, with
\begin{equation}\label{ff:tooth}
 h^*N_{\cE/\cS}\simeq\cO_{\PP^1}(-1),\qquad
 h^*T_{\cE}(-\log(\cD|_{\cE}))\ \text{globally generated}.
\end{equation}
The map can be chosen with nonconstant coarse image in $E$ meeting the complement of $D$.
\end{lem}
\begin{proof}
Temporarily give $E$ root order one, and denote the corresponding stacks by
$\cE^0\subset\cS^0$. We first identify the roots induced on $E$ by adjunction. On a chart
$\nu\colon Z\to Y$ of Lemma~\ref{ff:charts}, with reduced inverse images $E_Z,D_Z$, one has
\begin{align*}
 K_Z+E_Z+D_Z&=\nu^*(K_Y+\Delta+E+D),\\
 K_Z+E_Z&=\nu^*\Bigl(K_Y+\Delta+E+\sum_i(1-1/n_i)D_i\Bigr).
\end{align*}
The pair in the second line is plt by decreasing the coefficients of all the other components
of the integral part and applying finite pullback. Thus $E_Z$ is normal Cartier. The ambient
chart is regular at every codimension-one point of $E_Z$, since the quotient of the local ring
by a Cartier parameter is regular there.

By dlt adjunction $E$ is normal and the different $\Gamma_E$ gives a dlt pair $(E,\Gamma_E)$
\cite[Theorems~4.9 and~4.16]{Kol}. Off $D|_E$ the different on $E_Z$ is zero in codimension one
by the regularity just proved. Taking pluricanonical residues in the first equality, using
\'etaleness at the generic point of $E$, gives
\[
             1=e_P(1-\operatorname{coeff}_P\Gamma_E)
\]
for a prime $P$ of $E$ outside $D|_E$, where $e_P$ is the ramification order above it on the
chart of $E_Z\to E$. At the generic point of each component of $D|_E$ the pair is simple normal
crossings by the dlt intersection property. The different has coefficient one there, and the
ramification order is the prescribed $n_i$ for the unique $D_i$ containing that component. In
particular $\lfloor\Gamma_E\rfloor=D|_E$ is reduced and $\Q$-Cartier.

Over an open of $E$ with complement of codimension at least two, $\cE^0$ is the separate root
stack with the orders just computed. Indeed, the coarse space of the full reduced inverse image
is finite birational over $E$, hence is $E$ by normality. The generic inertia is trivial.
Remove a subset of codimension at least two to obtain smooth charts, with smooth disjoint
branch divisors on the base and simple normal crossings integral boundary upstairs. For each
branch divisor its pullback is the product of its ramification index and its reduced inverse
image. This defines a map to the separate root stack. At a geometric generic point of each
branch the inertia acts faithfully on its normal parameter in the chart of $E$ by tameness and
trivial generic inertia. The root line thus detects the entire stabilizer. The image of the
locus of nontrivial kernels on stabilizers is closed, by finiteness of the inertia and the fact
that its identity section is open and closed. Removing that image makes the map representable,
still with complement of codimension at least two. The map is proper since the source is proper
over its coarse space by the finite charts and the target is separated. Its geometric fibres
are finite. It is birational, hence an isomorphism by normality of the root stack, as one sees
on \'etale charts.

Take the Stein factorization of $E$ over its image in the contraction target. Restrict the
Stein base to a smooth affine dense open. The generic fibre is normal by localization. It is
geometrically integral by the Stein condition and geometrically normal in characteristic zero.
By generic flatness and openness of these properties we can take a general normal integral
closed fibre $F$. It is projective and $1\le\dim F<n$. The deleted subset of $E$ has
codimension at least two on $F$ by fibre dimension. We shrink the base further so that the
smooth open and its strata are smooth over the base.

Let $\Gamma_F$ be the closure on $F$ of the restriction of the horizontal components of
$\Gamma_E$ on this open. Its coefficients are unchanged on each branch. For a dlt log
resolution $\sigma\colon\widetilde E\to E$ write
\[
              K_{\widetilde E}+\widetilde\Gamma=\sigma^*(K_E+\Gamma_E)
\]
with exceptional coefficients less than one. By generic smoothness this resolution and all the
strata of its simple normal crossings divisor restrict to a log resolution on $F$. The
exceptional images still have codimension at least two on general fibres, and every exceptional
divisor on the restricted resolution comes from the exceptional support. Adjunction on the
smooth open and normality of $F$ give
\[
                  K_F+\Gamma_F\sim_\Q (K_Y+\Delta+E+D)|_F .
\]
Restricting the crepant equality with the same base volume form on both sides preserves the
exceptional coefficients, so $(F,\Gamma_F)$ is dlt. Its integral part agrees with $(D|_E)|_F$
in codimension one and is $\Q$-Cartier since $D$ is $\Q$-Cartier on $Y$. The negative of its
adjoint is ample by the choice of the contraction.

Proposition~\ref{prop:freeprojective} in the smaller dimension gives a logarithmically free
curve on the root stack over the smooth simple normal crossings open of $F$. By
Lemma~\ref{lem:deform} it avoids the additional excluded subset of codimension at least two.
The root stack on this open agrees with the restriction of the fibre of $\cE^0$, since the
formation of a root stack commutes with base change. If a divisor splits on the fibre, its
branches are disjoint on the indicated open. A root along their union is then equivalent to the
separate roots, as can be checked on the complement of all but one branch. The pullback of the
logarithmic tangent of $\cE^0$ is an extension of a trivial bundle by the generated logarithmic
tangent along the fibre. The extension splits by vanishing of $H^1$ on $\PP^1$.

Deform the curve in this open of $\cE^0$ and evaluate at a point off all roots. The curves are
vertical, since their maps to the affine Stein base are constant. By Lemma~\ref{lem:deform}
evaluation is smooth after shrinking around the chosen map. The pullbacks of the normal line of
$\cE^0$ in $\cS^0$ to the curves of a connected parameter neighbourhood have the same negative
degree $-e$. Indeed $-E$ is relatively ample by negativity and relative Picard number one, and
a Cartier multiple of $E$ pulls back to the same multiple of $\cE^0$. Every geometric point of
the resulting open of evaluation values lies on a curve of this family, since a nonempty fibre
of finite type over an algebraically closed field has a rational point.

Choose $e$ as the root order of $E$. The reduced root over $\cE^0$ is the gerbe of $e$-th roots
of its normal line. Lift each map by taking $\cO_{\PP^1}(-1)$ with zero section and an
isomorphism of its $e$-th power with the pulled-back normal line. The lift can match any
specified lift of the marked value over an algebraically closed field. The tangent bundle of
this gerbe is pulled back from $\cE^0$ since its band is finite \'etale, and its normal line in
$\cS$ is the universal root. This proves \eqref{ff:tooth}.
\end{proof}

\subsection{Smoothing a comb}

We spell out how the same normal degree allows us to carry a free curve across a divisorial
contraction \cite[Proposition~5.1]{Xu}.

\begin{lem}\label{lem:comb}
Let $f\colon\PP^1\to(\cS,\cE+\cD)$ be logarithmically free with $f^*\cE=\sum_{a=1}^m [p_a]$ for
distinct points $p_a$ mapping off $\cD$. Suppose that through each $f(p_a)$ there is a curve as
in Lemma~\ref{lem:vertical}. Attaching these curves to $f$ at the $p_a$ gives a map which
deforms to a logarithmically free map $\PP^1\to(\cS\setminus\cE,\cD|_{\cS\setminus\cE})$.
\end{lem}
\begin{proof}
If $m=0$ there is nothing to prove. Otherwise choose on each attached curve a marked point and
an isomorphism of its image with $f(p_a)$. Each attachment is a geometric pushout along a
closed point, by the fibre product description of the local ring of a node. Hence the maps glue
by \cite[Lemma~4.5]{AHLHR}. Write $u\colon C\to\cS$ for the resulting map,
$L=T_{\cS}(-\log\cD)$ and $N=N_{\cE/\cS}$. Choose $z$ on the handle away from both divisors. On
the handle and on each tooth $h$ we have exact sequences
\[
\begin{aligned}
 0&\longrightarrow f^*T_{\cS}(-\log(\cE+\cD))\longrightarrow f^*L
                           \longrightarrow\bigoplus_a N|_{f(p_a)}\longrightarrow0,\\
 0&\longrightarrow h^*T_{\cE}(-\log(\cD|_{\cE}))\longrightarrow h^*L
                           \longrightarrow\cO_{\PP^1}(-1)\longrightarrow0 .
\end{aligned}
\]
In the first sequence the last terms are skyscraper sheaves at the $p_a$ by transversality.
Twist by $-z$. The first term has vanishing $H^1$ by logarithmic freeness. Thus sections on the
handle can prescribe all the normal values at the nodes and $H^1(f^*L(-z))=0$. On every tooth
the second sequence gives the remaining tangential values and vanishing of $H^1(h^*L)$. The map
to the node fibres in the normalization sequence is therefore surjective. It follows that
\[
                       H^1(C,u^*L(-z))=0 .
\]
The inclusion $u^*L(-z)\to u^*T_{\cS}$ has finite-length cokernel, since no component maps into
$\cD$. Hence $H^1(C,u^*T_{\cS})=0$ as well.

Blow up the product of the handle with a line at the points $p_a$ on the central fibre. This
gives a smoothing of $C$. The deformation argument of Lemma~\ref{lem:deform} extends the map
after \'etale localization. On a nearby smooth fibre the logarithmic tangent for $\cD$ remains
generated by semicontinuity with the twist at $z$. The degree of the pullback of $\cE$ is
constant and equals $m+\sum_{a=1}^m(-1)=0$. Since the section through $z$ stays off $\cE$, the
nearby curve is disjoint from $\cE$. Its coarse map remains nonconstant by constancy of degree
against an ample line bundle.
\end{proof}

\subsection{Completion of the induction}
\begin{proof}[Proofs of Propositions~\ref{prop:freeprojective} and~\ref{prop:auxiliary}]
Let $n=1$. A birational morphism of normal curves is an isomorphism if it is proper. In the
projective case we apply Lemma~\ref{lem:free} to a finite cover of $X$ with the required
ramification orders. Indeed, to obtain the divisibility at finitely many points on a smooth
test curve, we can adjoin a sufficiently divisible root of a function with simple zeros there,
as in Lemma~\ref{lem:line}.

Assume the projective assertion below dimension $n$. Apply Lemma~\ref{lem:vertical} in reverse
order of the divisorial contractions of the program in Section~\ref{ff:vertical}, with the
orders on the original integral part fixed. In the projective case, take general complete
intersection curves of very ample divisors on $X$. These curves sweep a dense open and avoid
the complement of the smooth simple normal crossings locus over which $\mu$ is an isomorphism,
since this complement has codimension at least two. Their lifts after finite covers have
negative logarithmic canonical degree on the initial root stack by \eqref{eq:rootK}, since
$-(K_X+\Gamma)$ is nef and big. Lemma~\ref{lem:free} gives a logarithmically free rational
curve on this stack. By deformation we can require it to meet the isomorphism open, so it has
positive degree against the pullback of an ample divisor on $X$.

At a flip deform the curve off the inverse image of the flipping locus, using
Lemma~\ref{lem:deform}, and use the common stack open. At a divisorial contraction the
complement of the open of Lemma~\ref{lem:vertical} inside $\cE$ has codimension at least two in
$\cS$. Deform the curve to avoid this complement and the intersections with the other
components of the integral part, with transverse contacts along $\cE$. Lemma~\ref{lem:comb}
moves it off $\cE$. Each attached curve is contracted over $X$, so the degree over $X$ stays
positive. The resulting curve passes to the next model on its isomorphism open.

On the final small model deform once more to avoid the inverse image of the complement of the
smooth simple normal crossings locus of $(X,\Gamma)$. The stack there is the prescribed root
stack on $X$. This proves Proposition~\ref{prop:freeprojective} in dimension $n$.

In the affine case only the choices in Lemma~\ref{lem:vertical} are required. The logarithmic
tangent in \eqref{ff:tooth} is generated, so $h^*T_{\cE}$ is generated at a point off $\cD$ and
hence globally on $\PP^1$. In particular $H^1(h^*T_{\cE})=0$. This proves part \textup{(iii)}
of Proposition~\ref{prop:auxiliary}. The finite charts and their isomorphisms on opens commute
with extension of the ground field, and the evaluation argument in Lemma~\ref{lem:vertical}
works over every algebraically closed extension.
\end{proof}

\end{document}